\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}

\renewcommand{\baselinestretch}{1.20}
\rmfamily{\fontsize{12pt}{\baselineskip}\selectfont}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[shortlabels]{enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage[left=27mm,right=27mm,top=27mm,bottom=27mm,
headheight=14pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\usepackage{capt-of}
\usepackage{tikz}
\definecolor{linkblue}{RGB}{26,63,99}
\usepackage[colorlinks=true,bookmarksnumbered=true,
pdfdisplaydoctitle=true,pdfencoding=auto,pdfauthor={Mingfeng Zhao},
pdftitle={Proper stable minimal immersions with super-Euclidean volume growth},
pdfsubject={Minimal hypersurfaces in Euclidean space}]{hyperref}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\tr}{tr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{definition}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\allowdisplaybreaks[1]
\title[Volume growth of proper stable minimal immersions]
{Proper stable minimal immersions with\\ super-Euclidean volume growth}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu, China.}
\email{mingfengzhao@swufe.edu.cn}

\begin{document}
	
	\begin{abstract}
		In this paper, we study a question of Chodosh on the volume growth
		of complete two-sided stable minimal immersions in Euclidean space.
		For any $n\geq 7$, we construct such an immersion of $\R^n$ into
		$\R^{n+1}$ for which both the intrinsic and the extrinsic volumes
		of balls of radius $R$ grow like $R^{n+1}$. Moreover, the immersion
		is proper, each image point has at most two preimages, and the two
		sheets intersect transversely at every double point. In particular,
		our examples answer Chodosh's question in the negative. We obtain
		these examples by replacing rotations with screw motions and
		solving the resulting minimal surface equation. We prove stability
		by constructing a positive supersolution of the Jacobi equation.
	\end{abstract}
	\maketitle
	
	\begingroup
	\setlength{\parskip}{1pt}
	\renewcommand{\baselinestretch}{1.10}\selectfont
	\tableofcontents
	\endgroup
	
	\hypersetup{citecolor=green!42!black}
	
	\section{Introduction}\label{sec:1}
	
	The volume growth of complete stable minimal hypersurfaces plays an
	important role in the study of the stable Bernstein problem. In~\cite[\S25, Open Question 5]{ChNotes}, Chodosh asked whether a complete
	two-sided stable minimal immersion in Euclidean space has Euclidean
	volume growth. One can ask this question for the intrinsic balls of
	the hypersurface as well as for its intersections with Euclidean
	balls. In this paper, we consider both questions.
	
	Let $X:M^n\longrightarrow\R^{n+1}$ be a smooth minimal immersion of
	a connected manifold without boundary. We denote by $g$ and $A$ the
	induced metric and the second fundamental form, respectively. We
	assume that $(M,g)$ is complete and that $X$ is two-sided, that is,
	$X$ admits a globally defined unit normal. We say that $X$ is stable
	if
	\begin{align*}
		\int_M |A|^2\phi^2\,d\vol_g\leq
		\int_M|\nabla_g\phi|^2\,d\vol_g
		\qquad\textnormal{for all }\phi\in C_c^\infty(M).
	\end{align*}
	
	For a fixed point $o\in M$, let's define
	\begin{align*}
		V_{\rm int}(R)&:=\vol_g\big(B_R^g(o)\big),\\
		V_{\rm ext}(R)&:=\vol_g\big(X^{-1}(B_R^{\R^{n+1}}(X(o)))\big),
		\qquad R>0.
	\end{align*}
	In particular, $V_{\rm ext}(R)$ counts the volume of each sheet of
	the immersion. We say that $X$ has intrinsic (respectively, extrinsic)
	Euclidean volume growth if there exists a constant $C>0$ such that
	\begin{align*}
		V_{\rm int}(R)\leq CR^n
		\quad\textnormal{(respectively, }V_{\rm ext}(R)\leq CR^n\textnormal{)}
		\qquad\textnormal{for all }R\geq 1.
	\end{align*}
	Here $C$ may depend on $X$ and $o$.
	
	Our main result is the following theorem.
	
	\begin{theorem}\label{thm:1-1}
		For any integer $n\geq 7$, there exists a smooth, complete, proper,
		two-sided stable minimal immersion $X:\R^n\longrightarrow\R^{n+1}$
		with the following properties.
		\begin{enumerate}[(a)]
			\item For $o=0$, there exist two constants $0<c\leq C<\infty$ such that
			\begin{align}\label{eqn:1-1}
				cR^{n+1}\leq V_{\rm int}(R)\leq V_{\rm ext}(R)\leq CR^{n+1}
				\qquad\textnormal{for all }R\geq 1.
			\end{align}
			\item Every point of $X(\R^n)$ has at most two preimages. There
			exist double points, and the two sheets intersect transversely
			at each double point.
		\end{enumerate}
	\end{theorem}
	
	\begin{remark}\label{rem:1-1}
		For the immersion we construct, \eqref{eqn:1-1} also holds if
		we count each point of $X(\R^n)$ only once. In fact, for any $x\in X(\R^n)$, let's define
		$N_X(x):=\#X^{-1}(x)$. Since $X$ is proper, the inverse image of
		the closed ball $\overline B$, where $B=B_R^{\R^{n+1}}(X(o))$,
		is compact. It lies in a closed Euclidean ball in $\R^n$ on
		which $X$ is Lipschitz since $DX$ is bounded there. By the area formula~\cite[\S3.2.3]{Fed} and the
		identity $\sqrt{\det((DX)^t DX)}=\sqrt{\det g}$, we have
		\begin{align*}
			V_{\rm ext}(R)
			&=\int_{X(\R^n)\cap B} N_X(x)\,d\mathcal H^n(x)\\
			&=\mathcal H^n\big(X(\R^n)\cap B\big).
		\end{align*}
		Indeed, by \textbf{Proposition~\ref{prop:2-1}}, the double points have zero
		$\mathcal H^n$ measure. Hence $N_X(x)=1$ for $\mathcal H^n$-almost
		every $x\in X(\R^n)$.
	\end{remark}
	
	\begin{remark}\label{rem:1-2}
		The immersion in \textbf{Theorem~\ref{thm:1-1}} has double points,
		so this construction does not answer the corresponding question
		for embeddings. Chodosh~\cite[\S13, item (4) following Theorem 13.6]{ChICM}
		also asked whether a complete two-sided stable minimal immersion
		in high dimension can have exponential intrinsic volume growth.
		The growth in \eqref{eqn:1-1} is polynomial.
	\end{remark}
	
	\subsection{Intrinsic and extrinsic volume growth}
	
	For any $p\in M$, we have $|X(p)-X(o)|\leq d_g(p,o)$. In particular,
	\begin{align*}
		B_R^g(o)\subseteq X^{-1}\big(B_R^{\R^{n+1}}(X(o))\big)
		\qquad\textnormal{for all }R>0.
	\end{align*}
	By~\cite[\S7]{Yau} and~\cite[Lemma 8.9]{ChStable}, we obtain
	\begin{align*}
		\omega_n R^n\leq V_{\rm int}(R)\leq V_{\rm ext}(R)
		\qquad\textnormal{for all }R>0,
	\end{align*}
	where $\omega_n$ denotes the volume of the unit ball in $\R^n$.
	If $X$ is proper, then the monotonicity formula~\cite{Allard}
	implies that $R^{-n}V_{\rm ext}(R)$ is nondecreasing in $R$.
	The monotonicity of $R^{-n}V_{\rm int}(R)$ was proved by Meeks and
	P\'erez~\cite{MP} for surfaces and by Florit-Simon~\cite[Lemma 2.1]{FS} in arbitrary dimensions.
	
	One may ask whether the two volume ratios have the same limit as
	$R$ goes to infinity. Florit-Simon~\cite[Theorem 1.1]{FS} proved
	that for any smooth complete connected minimal immersion in any
	codimension, we have
	\begin{align*}
		\lim_{R\longrightarrow\infty}\frac{V_{\rm int}(R)}{R^n}
		=\lim_{R\longrightarrow\infty}\frac{V_{\rm ext}(R)}{R^n}.
	\end{align*}
	The two limits may be infinite. If they are finite, then the
	immersion is proper. On the other hand, by \textbf{Theorem~\ref{thm:1-1}},
	even for a proper stable minimal immersion of multiplicity at most
	two, both ratios can grow linearly in $R$.
	
	\subsection{Volume growth and the stable Bernstein problem}
	
	For $2\leq n\leq5$, the curvature estimates of Schoen, Simon and
	Yau~\cite{SSY} imply flatness for complete two-sided stable minimal
	hypersurfaces with Euclidean volume growth. For $n=6$, under an
	extrinsic volume bound of order $R^6$, Schoen and Simon~\cite{SS}
	proved flatness for embeddings, and Bellettini~\cite{Bel} proved
	it for immersions. Florit-Simon~\cite[Theorem 1.3]{FS} showed that
	the intrinsic bound suffices in this dimension.
	
	The flatness theorem now holds without a volume bound for
	$2\leq n\leq6$. For $n=2$, this is due to do Carmo and Peng~\cite{dCP},
	Fischer-Colbrie and Schoen~\cite[Corollary 4]{FCS}, and
	Pogorelov~\cite{Pog}. Chodosh and Li~\cite{CL} proved the result
	for $n=3$, Chodosh, Li, Minter and Stryker~\cite{CLMS} for $n=4$,
	and Mazet~\cite{Maz6} for $n=5$. Hong, Li and Wang~\cite[Theorem 1.1
	and Corollary 1.2]{HLW} proved it for $n=6$ and deduced the
	lower-dimensional cases by taking products. For $n=1$, a minimal
	curve parametrized by arc length satisfies $X''=0$.
	
	Consequently, if $X$ is stable and $n\leq 6$, then $X$ is a local
	isometry into an affine $n$-plane. By the completeness of $M$ and~\cite[Theorem 6.23]{Lee}, $X$ is a covering map. Since the plane
	is simply connected and $M$ is connected, $X$ is an isometry. In particular, we have
	\begin{align*}
		V_{\rm int}(R)=V_{\rm ext}(R)=\omega_nR^n
		\qquad\textnormal{for all }R>0.
	\end{align*}
	Hence $n=7$ is the smallest dimension in which the conclusion of
	\textbf{Theorem~\ref{thm:1-1}} can hold.
	
	\subsection{The construction of the immersion}
	
	In order to explain the main idea of the proof of
	\textbf{Theorem~\ref{thm:1-1}}, let's consider the rotational minimal
	hypersurface in $\R^{n-1}\times\R^2$ defined by
	\[
	|\xi|=f(|Y|),\qquad (Y,\xi)\in\R^{n-1}\times\R^2,
	\]
	where $f(0)=1$ and $f(r)\sim r/\sqrt{n-2}$ as $r\longrightarrow\infty$.
	For any fixed $Y$, the intersection of this hypersurface with
	$\{Y\}\times\R^2$ is a circle of radius $f(|Y|)$. The asymptotic
	cone is defined by $|Y|^2=(n-2)|\xi|^2$.
	
	If $n\geq 8$, then the cone $|Y|^2=(n-2)|\xi|^2$ is area minimizing
	by~\cite[Theorem 1.1]{Dav}, and the foliation theorem of Hardt and
	Simon~\cite{HS} applies. When $n=7$, the cone in $\R^6\times\R^2$
	is stable but does not minimize area~\cite{AR,Dav}. In this case,
	Lin~\cite[Corollary on p.~210 and its proof]{Lin} constructed a
	foliation of $|Y|^2<5|\xi|^2$ by homothetic stable minimal
	hypersurfaces.
	
	What happens if we allow the angular variable $\theta$ to vary
	from $-\infty$ to $\infty$? At $Y=0$, the length of one full turn
	is $2\pi$. Hence a curve of length $R$ can make a number of turns
	proportional to $R$ at $Y=0$ and still travel a distance comparable
	to $R$ along a meridian. At the endpoint, the radius of the circle
	is also comparable to $R$. This explains the extra factor $R$ in
	the intrinsic volume. In \textbf{Proposition~\ref{prop:A-1}}, we compute
	the limit of $R^{-n-1}V_{\rm int}(R)$ for this covering. However,
	by periodicity, the inverse image of any Euclidean ball centered
	at the base point has infinite volume.
	
	In order to obtain a proper immersion, we replace the rotation by
	a screw motion. More precisely, for a fixed unit vector $E\in\R^{n-1}$
	and a positive constant $a$, we look for an immersion of the form
	\begin{align*}
		X_a(Y,\theta)=\big(Y+a\theta E,F(Y)(\cos\theta,\sin\theta)\big),
		\qquad (Y,\theta)\in\R^{n-1}\times\R.
	\end{align*}
	Since $X_a(Y,\theta+2\pi)-X_a(Y,\theta)=(2\pi a E,0)$, two
	successive turns no longer coincide. If $F$ grows linearly and
	$X_a(Y,\theta)$ is bounded, then $F(Y)$ is bounded, which implies
	that $Y$ is bounded. It follows from $a>0$ and the boundedness of
	$Y+a\theta E$ that $\theta$ is bounded as well. Hence $X_a$ is
	proper. To estimate the number of preimages, we write $Y=(y,z)$
	in coordinates for which $E$ is the last coordinate vector. For any fixed $y$, we will show that the
	function $z\mapsto F(y,z)$ is even and strictly increasing on
	$[0,\infty)$.
	
	\subsection{The equation for the function \texorpdfstring{$F$}{F}}
	
	For $\mu=a^2$, the mean curvature of $X_a$ is a positive multiple
	of $P_\mu(F)$, where $P_\mu$ is defined in \textbf{Section~\ref{sec:2}}.
	Since $P_0(f)=0$, it is natural to consider the linearized operator
	$L:=D_FP_0(f)$. By \textbf{Lemma~\ref{lem:4-1}}, we have
	\begin{align*}
		L(f^{-5/2})\leq -\frac1{24} f^{-9/2}
		\qquad\textnormal{for all }Y\in\R^{n-1}.
	\end{align*}
	This estimate holds also when $n=7$. On each ball we compare the
	solution of $Lu=g_0$ with zero boundary values with multiples of
	$f^{-5/2}$. For $g_0$ in the weighted H\"older space of
	\textbf{Section~\ref{sec:4}}, $g_0=O(r^{-9/2})$ and the comparison
	yields $u=O(r^{-5/2})$ uniformly in the radius of the ball.
	The lower bound for $f-rf'$ allows us to prove convergence as the
	radius tends to infinity and uniqueness in this class. Here $r=|Y|$.
	
	The difficulty is that the leading term of $P_\mu(f)$ is of
	order $\mu r^{-3}$. To apply the above estimate, we have to cancel
	this term. On the cone, its angular part is a linear combination
	of a constant and a spherical harmonic of degree two. This enables
	us to find explicitly a function $Q$ of order $r^{-1}$ such that
	$P_\mu(f+\mu Q)=O(|\mu|r^{-5})$. By the implicit function theorem,
	we obtain a solution of the form
	\[
	F_\mu=f+\mu Q+U(\mu),\qquad U(\mu)=O(|\mu|r^{-5/2}).
	\]
	For sufficiently small $\mu>0$, we still have
	$D_FP_\mu(F_\mu)[f^{-5/2}]<0$. By \textbf{Lemma~\ref{lem:2-2}}, the normal
	component of the corresponding variation is a positive
	supersolution of the Jacobi equation. In particular, the stability
	inequality holds for arbitrary compactly supported test functions,
	including those depending on $\theta$.
	
	\section{Screw motions and the profile equation}\label{sec:2}
	
	In this section, we study a family of immersions obtained by screw
	motions. We will derive the equation satisfied by the profile of a
	minimal immersion and establish a sufficient condition for its
	stability. We will also show how the growth and monotonicity of the
	profile determine the volume growth and the number of preimages of
	each point.
	
	Throughout the construction, we write $k=n-2\geq 5$ and
	$\R^{n+1}=\R^{k+1}\times\R^2$. For $Y=(y,z)\in\R^k\times\R$, we
	denote by $E$ the unit vector in the positive $z$-direction.
	Let's define
	\begin{align*}
		r:=|Y|,\qquad \rho:=(1+r^2)^{1/2},\qquad
		e(\theta):=(\cos\theta,\sin\theta).
	\end{align*}
	For any smooth positive function $F$ on $\R^{k+1}$ and any $a\in\R$,
	we consider the following map
	\begin{align}\label{eqn:2-1}
		X_a(Y,\theta)=\big(Y+a\theta E,F(Y)e(\theta)\big),
		\qquad (Y,\theta)\in\R^{k+1}\times\R.
	\end{align}
	Notice that $\theta$ varies over $\R$, even if $a=0$. If we replace
	$\theta$ by $\theta+t$, then $Y+a\theta E$ is translated by $atE$ and
	$F(Y)e(\theta)$ is rotated through an angle $t$. In particular, we have
	\begin{align*}
		X_a(Y,\theta+2\pi)=X_a(Y,\theta)+(2\pi aE,0)
		\qquad\textnormal{for all }(Y,\theta)\in\R^{k+1}\times\R.
	\end{align*}
	
	For fixed $Y$, the curve $\theta\mapsto X_a(Y,\theta)$ is a helix
	of radius $F(Y)$ if $a>0$. For $a=0$ it traverses the same circle
	infinitely many times.
	
	\subsection{The mean curvature equation}
	
	In this subsection, we show that the mean curvature of $X_a$
	depends on $a$ only through $\mu=a^2$. Let's define
	\begin{align*}
		p:=DF,\qquad B:=I+\frac{\mu}{F^2}E\otimes E,\qquad
		W:=(1+p\cdot Bp)^{1/2}.
	\end{align*}
	Here $D$ denotes differentiation with respect to $Y$, and
	$(v\otimes w)\xi=v(w\cdot\xi)$. Since $F_z=DF\cdot E$, we have
	\begin{align*}
		Bp=p+\frac{\mu F_z}{F^2}E,\qquad\textnormal{and}\qquad
		W^2=1+|DF|^2+\frac{\mu F_z^2}{F^2}.
	\end{align*}
	The operator $P_\mu$ is defined by
	\begin{align}\label{eqn:2-2}
		P_\mu(F)=
		\left(B-\frac{Bp\otimes Bp}{W^2}\right):D^2F
		-\frac1F-\frac{\mu F_z^2}{F^3W^2},
	\end{align}
	where $S:T=\sum_{i,j}S_{ij}T_{ij}$. For a unit normal $\nu$, the second
	fundamental form and the mean curvature are defined by
	\begin{align*}
		A_{ij}=\langle\partial_{ij}X_a,\nu\rangle,\qquad
		H=\tr_g A=\sum_{i,j=1}^n g^{ij}A_{ij}.
	\end{align*}
	Here $(g^{ij})$ is the inverse of the metric matrix $(g_{ij})$.
	In particular, we take the full trace in the definition of $H$.
	
	\begin{lemma}\label{lem:2-1}
		For any $a\in\R$, the map $X_a$ defined by \eqref{eqn:2-1} is an
		immersion. Its induced metric $g$, volume element $d\vol_g$ and a
		global unit normal $\nu$ are given by
		\begin{align}
			g&=|dY+aE\,d\theta|^2+dF^2+F^2d\theta^2,\qquad
			d\vol_g=FW\,dY\,d\theta,\label{eqn:2-3}\\
			\nu&=\frac1W\left(-p,e(\theta)+\frac{aF_z}{F}e'(\theta)\right).
			\label{eqn:2-4}
		\end{align}
		With respect to this unit normal, we have $WH=P_\mu(F)$. In
		particular, $X_a$ is minimal if and only if $P_\mu(F)=0$ in $\R^{k+1}$.
	\end{lemma}
	
	\begin{proof}
		We write $e=e(\theta)$ and $e'=(-\sin\theta,\cos\theta)$. Notice
		that $e,e'$ form an orthonormal basis of $\R^2$ and $e''=-e$.
		For $1\leq i\leq k+1$, we denote by $e_i$ the $i$th coordinate
		vector in $\R^{k+1}$ and write $F_i=\partial_{Y_i}F$.
		By differentiating \eqref{eqn:2-1}, we obtain
		\begin{align*}
			\partial_{Y_i}X_a=(e_i,F_i e),\qquad
			\partial_\theta X_a=(aE,Fe').
		\end{align*}
		It follows that for any $(\xi,t)\in\R^{k+1}\times\R$, we have
		\begin{align*}
			dX_a(\xi,t)&=\big(\xi+atE,(p\cdot\xi)e+tFe'\big),\\
			|dX_a(\xi,t)|^2&=|\xi+atE|^2+(p\cdot\xi)^2+t^2F^2.
		\end{align*}
		If $dX_a(\xi,t)=0$, then $tF=0$. Since $F>0$, we must have $t=0$,
		which in turn implies $\xi=0$. Hence $X_a$ is an immersion, and
		the second equality proves the formula for $g$ in \eqref{eqn:2-3}.
		
		To find a unit normal, let's consider a vector of the form
		$(u,e+be')$. This vector is orthogonal to $\partial_{Y_i}X_a$ for
		all $1\leq i\leq k+1$ if and only if $u_i+F_i=0$ for all $i$,
		that is, $u=-p$. On the other hand, by the orthogonality to
		$\partial_\theta X_a$, we have
		\[
		\langle(-p,e+b e'),(aE,Fe')\rangle=-aF_z+bF=0.
		\]
		Hence $b=aF_z/F$. Since
		\begin{align*}
			|(-p,e+be')|^2=1+|p|^2+\frac{\mu F_z^2}{F^2}=1+p\cdot Bp=W^2,
		\end{align*}
		we obtain \eqref{eqn:2-4} by dividing this vector by $W$.
		
		In order to calculate $d\vol_g$ and $H$, we need the determinant
		and the inverse of $g$. In the coordinates $(Y_1,\ldots,Y_{k+1},\theta)$,
		we can write
		\begin{align*}
			g=\begin{pmatrix}I+pp^t & aE\\ aE^t & F^2+a^2\end{pmatrix}
			=G+\ell\ell^t,\qquad
			G=\begin{pmatrix}I&aE\\aE^t&F^2+a^2\end{pmatrix},\qquad
			\ell=\binom{p}{0}.
		\end{align*}
		Here $\ell\ell^t$ corresponds to $dF^2$. Since $E^tE=1$, subtracting
		$aE^t$ times the upper block of rows of $G$ from the last row yields
		$(0,F^2)$. The resulting matrix is upper triangular, which implies
		that $\det G=F^2$.
		
		For any $u\in\R^{k+1}$ and $s\in\R$, let's consider the equation
		$G\binom{\xi}{t}=\binom{u}{s}$. The first row of blocks
		yields $\xi=u-atE$. By substituting this expression into the last
		equation $aE\cdot\xi+(F^2+a^2)t=s$, we obtain
		\begin{align*}
			\xi=u-atE,\qquad aE\cdot u+F^2t=s,
			\qquad
			t=F^{-2}(s-aE\cdot u).
		\end{align*}
		It follows that $\xi=Bu-aF^{-2}sE$. In particular, we have
		\begin{align*}
			G^{-1}=\begin{pmatrix} B & -aF^{-2}E \\ -aF^{-2}E^t & F^{-2}\end{pmatrix},
			\qquad v:=G^{-1}\ell=\binom{Bp}{-aF_z/F^2}.
		\end{align*}
		
		Since $G$ is invertible and $1+\ell^t G^{-1}\ell=1+p\cdot Bp=W^2>0$,
		the matrix determinant lemma and the Sherman--Morrison formula yield
		\begin{align*}
			\det g&=\det G\,(1+\ell^t G^{-1}\ell)=F^2W^2,\\
			g^{-1}&=G^{-1}-\frac{G^{-1}\ell\ell^tG^{-1}}{1+\ell^tG^{-1}\ell}
			=G^{-1}-W^{-2}vv^t.
		\end{align*}
		Since $F,W>0$, we obtain $d\vol_g=FW\,dY\,d\theta$.
		
		In particular, if we denote the upper left, upper right and lower
		right blocks of $g^{-1}$ by $g^{YY}$, $g^{Y\theta}$ and
		$g^{\theta\theta}$, respectively, then
		\begin{align*}
			g^{YY}&=B-W^{-2}Bp\otimes Bp,\\
			g^{Y\theta}&=-aF^{-2}\big(E-W^{-2}F_z Bp\big),\\
			g^{\theta\theta}&=F^{-2}-\mu F^{-4}W^{-2}F_z^2.
		\end{align*}
		
		Since $Y+a\theta E$ is linear in $(Y,\theta)$, by differentiating
		\eqref{eqn:2-1} twice, we have
		\begin{align*}
			\partial_{Y_iY_j}X_a=(0,F_{ij}e),\qquad
			\partial_{Y_i\theta}X_a=(0,F_i e'),\qquad
			\partial_{\theta\theta}X_a=(0,-Fe).
		\end{align*}
		Taking the inner product of each vector with $W\nu$ in
		\eqref{eqn:2-4}, we obtain
		\begin{align*}
			WA_{YY}=D^2F,\qquad WA_{Y\theta}=\frac{aF_z}{F}\,p,\qquad
			WA_{\theta\theta}=-F.
		\end{align*}
		By the definition of $H$ and the symmetry of $g^{-1}$ and $A$, we have
		\begin{align*}
			WH=g^{YY}:D^2F+2\frac{aF_z}{F}\,g^{Y\theta}\cdot p
			-Fg^{\theta\theta}.
		\end{align*}
		Here the factor $2$ comes from the terms with indices $(Y_i,\theta)$
		and $(\theta,Y_i)$. Since $E\cdot p=F_z$ and $p\cdot Bp=W^2-1$,
		we obtain
		\begin{align*}
			g^{Y\theta}\cdot p
			=-\frac{aF_z}{F^2}\left(1-\frac{p\cdot Bp}{W^2}\right)
			=-\frac{aF_z}{F^2W^2}.
		\end{align*}
		Substituting this equality and the formula for $g^{\theta\theta}$
		into the last two terms of $WH$, we have
		\begin{align*}
			2\frac{aF_z}{F}\,g^{Y\theta}\cdot p-Fg^{\theta\theta}
			&=-\frac{2\mu F_z^2}{F^3W^2}-\frac1F+\frac{\mu F_z^2}{F^3W^2}\\
			&=-\frac1F-\frac{\mu F_z^2}{F^3W^2}.
		\end{align*}
		Combining this with the formula for $g^{YY}$ and using
		\eqref{eqn:2-2}, we conclude that $WH=P_\mu(F)$.
	\end{proof}
	
	\subsection{A sufficient condition for stability}
	
	In this subsection, we assume that $F$ is a positive solution of
	$P_\mu(F)=0$ in $\R^{k+1}$. The linearized operator at $F$ is
	defined by
	\begin{align*}
		D_FP_\mu(F)[\psi]
		=\left.\frac{d}{dt}P_\mu(F+t\psi)\right|_{t=0},
	\end{align*}
	where we keep $\mu$ fixed. We denote by $J=\Delta_g+|A|^2$ the
	Jacobi operator of $X_a$, with $\Delta_g=\operatorname{div}_g\nabla_g$.
	Notice that $\psi$ depends only on $Y$, whereas a test function
	for the stability inequality may depend on both $Y$ and $\theta$.
	
	We use the following relation between the linearized profile
	equation and the Jacobi equation on the immersion.
	
	\begin{lemma}\label{lem:2-2}
		If $F$ is a smooth positive solution of $P_\mu(F)=0$, then
		for any smooth function $\psi=\psi(Y)$, we have
		\begin{align}\label{eqn:2-5}
			J\left(\frac{\psi}{W}\right)=\frac1W D_F P_\mu(F)[\psi].
		\end{align}
		Moreover, if $\psi>0$ and $\eta=\psi/W$, then for any
		$\phi\in C_c^\infty(\R^{k+1}\times\R)$, we have
		\begin{equation}\label{eqn:2-6}
			\begin{aligned}
				\int \big(|\nabla_g\phi|^2-|A|^2\phi^2\big)\,d\vol_g
				&=\int \eta^2\left|\nabla_g\left(\frac{\phi}{\eta}\right)\right|^2d\vol_g\\
				&\quad-\int\frac{D_FP_\mu(F)[\psi]}{\psi}\,\phi^2\,d\vol_g .
			\end{aligned}
		\end{equation}
		In particular, if $D_FP_\mu(F)[\psi]\leq 0$ for some $\psi>0$,
		then $X_a$ is stable.
	\end{lemma}
	
	\begin{proof}
		For fixed $a$, we replace $F$ by $F+t\psi$ in \eqref{eqn:2-1}.
		To compute the variation at a given point, we may multiply its
		velocity by a smooth cutoff on the parameter space which is one in
		a neighborhood of that point. The resulting variation has compact
		support and remains an immersion for small $|t|$. Near the point
		under consideration, its normal speed at $t=0$ is
		\begin{align*}
			\eta=\langle (0,\psi e),\nu\rangle
			=\frac{\psi}{W}\left(1+\frac{aF_z}{F}\langle e,e'\rangle\right)
			=\frac{\psi}{W}.
		\end{align*}
		Here we used \eqref{eqn:2-4}. We denote the resulting variation
		by $\widetilde X_t$, with $\widetilde X_0=X_a$, and decompose its velocity as
		$\partial_t\widetilde X_t=d\widetilde X_t(T_t)+\eta_t\nu_t$, where $\eta_0=\eta$ near
		the given point. Since $T_t$ is smooth and compactly supported,
		the equation $\partial_t\sigma_t=-T_t\circ\sigma_t$ with
		$\sigma_0=\mathrm{id}$ defines a flow for small $|t|$. We have
		\begin{align*}
			\partial_t(\widetilde X_t\circ\sigma_t)
			&=\big(\partial_t \widetilde X_t-d\widetilde X_t(T_t)\big)\circ\sigma_t
			=(\eta_t\nu_t)\circ\sigma_t,\\
			\left.\partial_t(H_t\circ\sigma_t)\right|_{t=0}
			&=\dot H-T_0(H)=\dot H,
		\end{align*}
		since $H$ vanishes identically. Hence this normal variation has
		the same mean curvature derivative at $t=0$.
		
		With our convention $A_{ij}=\langle\partial_{ij}X_a,\nu\rangle$,
		the scalar mean curvature is the negative of that in~\cite[Definition 1.1]{ChStable}.
		The normal variation formula~\cite[equation (1.3)]{ChStable} and
		the vanishing of the ambient Ricci curvature therefore imply
		$\dot H=\Delta_g\eta+|A|^2\eta$. By \textbf{Lemma~\ref{lem:2-1}},
		\begin{align*}
			D_FP_\mu(F)[\psi]
			=\left.\frac{d}{dt}(W_tH_t)\right|_{t=0}
			=\dot W H+W\dot H=WJ\eta,
		\end{align*}
		which proves \eqref{eqn:2-5}.
		
		For $\psi>0$, the function $v=\phi/\eta$ is smooth and compactly
		supported. We use the ground state identity as in~\cite[Lemma 2.4]{PT}.
		In our notation the product rule yields
		\begin{align*}
			|\nabla_g(\eta v)|^2
			&=\eta^2|\nabla_g v|^2+\langle\nabla_g\eta,\nabla_g(\eta v^2)\rangle_g,\\
			|\nabla_g\phi|^2-|A|^2\phi^2
			&=\eta^2|\nabla_g v|^2
			+\operatorname{div}_g(\eta v^2\nabla_g\eta)-\eta v^2J\eta.
		\end{align*}
		The divergence integrates to zero by compact support. Since
		$\eta v^2J\eta=\phi^2J\eta/\eta$ and
		$J\eta/\eta=D_FP_\mu(F)[\psi]/\psi$ by \eqref{eqn:2-5}, we obtain
		\eqref{eqn:2-6}. In particular, if $D_FP_\mu(F)[\psi]\leq0$, then
		the right hand side of \eqref{eqn:2-6} is nonnegative for every
		test function. This proves stability, as in~\cite[Proposition 2.5]{ChStable}.
	\end{proof}
	
	\subsection{Volume growth and double points}
	
	In this subsection, we consider $a>0$. The following proposition
	depends only on the properties of $F$ in \eqref{eqn:2-7}, so we
	do not assume that $F$ satisfies $P_\mu(F)=0$. For two positive
	functions $u,v$, we write $u\asymp v$ if $c v\leq u\leq C v$
	for some constants $c,C>0$.
	
	\begin{proposition}\label{prop:2-1}
		Suppose that $a>0$ and $F$ is a smooth positive function on
		$\R^{k+1}$ satisfying
		\begin{align}\label{eqn:2-7}
			F\asymp\rho,\qquad \sup |DF|<\infty,\qquad
			F(y,-z)=F(y,z),\qquad F_z(y,z)>0\quad\textnormal{for } z>0.
		\end{align}
		Then the immersion $X_a$ defined by \eqref{eqn:2-1} has the
		following properties.
		\begin{enumerate}[(a)]
			\item The immersion $X_a$ is complete and proper.
			\item For $o=(0,0)$, there exist constants $c,C>0$
			depending only on $a$, $k$ and the bounds in \eqref{eqn:2-7} such that
			\begin{align}\label{eqn:2-8}
				c R^{k+3}\leq V_{\rm int}(R)\leq V_{\rm ext}(R)\leq C R^{k+3}
				\qquad\textnormal{for all }R\geq 1.
			\end{align}
			\item Every point of the image of $X_a$ has at most two
			preimages. There exist double points, and the two sheets intersect
			transversely at every double point. Moreover, the set of double
			points has zero $\mathcal H^n$ measure.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		By \eqref{eqn:2-7}, there exist constants $c_1,c_2>0$ such that
		\begin{align*}
			c_1\rho(Y)\leq F(Y)\leq c_2\rho(Y)
			\qquad\textnormal{for all }Y\in\R^{k+1}.
		\end{align*}
		In particular, $m:=\inf F>0$ and $M:=\sup|DF|<\infty$.
		
		\noindent (a) To prove properness, we bound $|Y|$ and
		$|\theta|$ whenever $|X_a(Y,\theta)-X_a(o)|<R$, where $R\geq 1$.
		Since $X_a(o)=(0,F(0)e(0))$, by \eqref{eqn:2-1}, we have
		\begin{align*}
			|X_a(Y,\theta)-X_a(o)|^2
			=|y|^2+(z+a\theta)^2+|F(Y)e(\theta)-F(0)e(0)|^2.
		\end{align*}
		By the triangle inequality, $|F(Y)-F(0)|<R$. In particular,
		$c_1|Y|\leq F(Y)<F(0)+R$. On the other hand, since $|z+a\theta|<R$,
		we have $a|\theta|\leq |z+a\theta|+|z|<R+|Y|$. Recalling that
		$a>0$ and writing $C_1=(F(0)+1)/c_1$, we obtain
		\begin{align}\label{eqn:2-9}
			|Y|< \frac{F(0)+R}{c_1}\leq C_1R,\qquad
			|\theta|<\frac{R+|z|}{a}\leq C_2R,\qquad C_2=\frac{1+C_1}{a}.
		\end{align}
		For any compact subset of $\R^{n+1}$ we can choose $R\geq 1$ so
		that the subset lies in $B_R^{\R^{n+1}}(X_a(o))$. Its preimage is
		bounded by \eqref{eqn:2-9} and closed by continuity. Hence the
		preimage is compact.
		
		Each piecewise smooth curve $\gamma$ has the same length as
		$X_a\circ\gamma$. Hence $|X_a(p)-X_a(o)|\leq d_g(p,o)$, and
		\[
		\overline B_R^g(o)\subseteq
		X_a^{-1}\big(\overline B_R^{\R^{n+1}}(X_a(o))\big).
		\]
		The right hand side is compact by properness. Since $d_g$ induces
		the manifold topology, the closed intrinsic ball is compact as
		well. Every $d_g$-Cauchy sequence lies in such a ball and therefore
		converges. This proves completeness.
		
		\noindent (b) For any $b,d>0$, let's define
		\begin{align*}
			D_{b,d}(R):=\{(Y,\theta)\in\R^{k+1}\times\R: |Y|<bR,\ |\theta|<dR\}.
		\end{align*}
		We claim that there exists a constant $\delta>0$ independent of
		$R$ such that $D_{\delta,\delta}(R)\subset B_R^g(o)$ for all $R\geq 1$.
		Indeed, by \eqref{eqn:2-3}, the length of a change of one radian
		at a fixed $Y$ is $\sqrt{a^2+F(Y)^2}$. To obtain a bound independent
		of $Y$ for this length, we vary the angle at the origin. More
		precisely, we join $o$ to $(Y,\theta)$ by the two curves
		\begin{align*}
			\gamma_1(s)=(0,s\theta),\qquad \gamma_2(s)=(sY,\theta),
			\qquad\textnormal{for } 0\leq s\leq 1.
		\end{align*}
		Since $\gamma_1'(s)=(0,\theta)$ and $\gamma_2'(s)=(Y,0)$, we have
		\begin{align*}
			|\gamma_1'(s)|_g^2&=(a^2+F(0)^2)\theta^2,\\
			|\gamma_2'(s)|_g^2&=|Y|^2+(DF(sY)\cdot Y)^2.
		\end{align*}
		Since $|DF(sY)\cdot Y|\leq M|Y|$, the sum of their lengths satisfies
		\begin{equation}\label{eqn:2-10}
			\begin{aligned}
				&\sqrt{a^2+F(0)^2}\,|\theta|
				+\int_0^1\!\sqrt{|Y|^2+(DF(sY)\cdot Y)^2}\,ds\\
				&\qquad\leq \sqrt{a^2+F(0)^2}\,|\theta|+\sqrt{1+M^2}\,|Y|.
			\end{aligned}
		\end{equation}
		If we choose $\delta>0$ such that
		$\delta(\sqrt{a^2+F(0)^2}+\sqrt{1+M^2})<1$, then the right hand
		side of \eqref{eqn:2-10} is less than $R$ for all
		$(Y,\theta)\in D_{\delta,\delta}(R)$. This proves the claim.
		
		Since $|X_a(p)-X_a(o)|\leq d_g(p,o)$, the claim and
		\eqref{eqn:2-9} imply
		\begin{align*}
			D_{\delta,\delta}(R)\subset B_R^g(o)
			\subset X_a^{-1}\big(B_R^{\R^{n+1}}(X_a(o))\big)
			\subset D_{C_1,C_2}(R).
		\end{align*}
		
		It remains to estimate $\vol_g(D_{b,d}(R))$ for fixed $b,d>0$.
		Since $|F_z|\leq |DF|\leq M$ and $F\geq m$, we have
		\begin{align*}
			1\leq W^2=1+|DF|^2+\frac{a^2F_z^2}{F^2}
			\leq 1+(1+a^2/m^2)M^2.
		\end{align*}
		In particular, $FW\asymp\rho$. By \eqref{eqn:2-3}, it suffices to
		integrate $\rho$ over $D_{b,d}(R)$. Since the interval for $\theta$
		has length $2dR$, by using polar coordinates $Y=r\omega$ with
		$\omega\in\Sph^k$ and $dY=r^k\,dr\,d\omega$, we obtain
		\begin{align*}
			\int_{D_{b,d}(R)}\rho\,dY\,d\theta
			=2dR\,|\Sph^k|\int_0^{bR}\!\sqrt{1+r^2}\,r^k\,dr.
		\end{align*}
		Multiplying $r\leq\sqrt{1+r^2}\leq r+1$ by $r^k$ and integrating
		over $[0,bR]$, we have
		\begin{align*}
			\frac{(bR)^{k+2}}{k+2}
			\leq \int_0^{bR}\!\sqrt{1+r^2}\,r^k\,dr
			\leq \frac{(bR)^{k+2}}{k+2}+\frac{(bR)^{k+1}}{k+1}.
		\end{align*}
		Hence $\vol_g(D_{b,d}(R))\asymp R^{k+3}$ for all $R\geq 1$.
		Taking $b=d=\delta$ for the lower bound and $b=C_1$, $d=C_2$ for
		the upper bound, we obtain \eqref{eqn:2-8}.
		
		\noindent (c) Suppose that $(y,s,\zeta)$ belongs to the image of
		$X_a$, where $s\in\R$ and $\zeta\in\R^2$. Since $F>0$, we have
		$\zeta\ne0$. By \eqref{eqn:2-1}, any preimage $(y,z,\theta)$ satisfies
		\begin{align*}
			F(y,z)=|\zeta|,\qquad s=z+a\theta,\qquad
			e(\theta)=\frac{\zeta}{|\zeta|}.
		\end{align*}
		For any fixed $y$, the function $F(y,\cdot)$ is even and strictly
		increasing on $[0,\infty)$ by \eqref{eqn:2-7}. Hence the first
		equation determines $|z|$ uniquely. For each of the at most two
		values of $z$, we must have $\theta=(s-z)/a$. This proves that
		$(y,s,\zeta)$ has at most two preimages.
		
		If there are two distinct preimages, then their $z$-coordinates
		must have opposite signs. Since their angles differ by an integer
		multiple of $2\pi$, we can write the preimages as $(y,z,\theta)$
		and $(y,-z,\theta+2\pi j)$ for some $j\in\mathbb Z\setminus\{0\}$.
		Comparing their axial coordinates, we have
		\begin{align*}
			z+a\theta=-z+a(\theta+2\pi j)
			\quad\Longleftrightarrow\quad z=\pi a j.
		\end{align*}
		Conversely, if $z=\pi a j$ for some nonzero integer $j$, then
		the two points have the same image by the evenness of $F$ in $z$
		and the periodicity of $e$. In particular, taking $j=1$, we obtain
		a double point.
		
		To show that the two sheets intersect transversely at any double
		point, we may assume that $z>0$ at one of the preimages. We denote
		the corresponding unit normals at $(y,z,\theta)$ and
		$(y,-z,\theta+2\pi j)$ by $\nu_+$ and $\nu_-$, respectively. By
		differentiating $F(y,-z)=F(y,z)$, we obtain
		\[
		D_yF(y,-z)=D_yF(y,z),\qquad F_z(y,-z)=-F_z(y,z).
		\]
		It follows that $W$ has the same value at both preimages. Since
		$e$ and $e'$ are $2\pi$-periodic, by \eqref{eqn:2-4}, we have
		\begin{align*}
			\nu_\pm\cdot(0,e(\theta))=W^{-1},\qquad
			\nu_\pm\cdot(E,0)=\mp W^{-1}F_z(y,z).
		\end{align*}
		The first equality implies $\nu_+\ne-\nu_-$ since $W>0$. By the
		second equality and the fact that $F_z(y,z)>0$, we also have
		$\nu_+\ne\nu_-$. Hence the two unit normals are linearly independent,
		which implies that the two tangent hyperplanes span $\R^{n+1}$.
		
		For each $j\in\mathbb Z\setminus\{0\}$, the hyperplane $z=\pi a j$
		in the domain has dimension $k+1=n-1$, with $k$ coordinates in $y$
		and one in $\theta$. In particular, it has zero $\mathcal H^n$
		measure. We can cover this hyperplane by a sequence of closed disks
		of increasing radii. On each disk, $X_a$ is Lipschitz since its
		derivative is bounded. Hence the image of the disk also has zero
		$\mathcal H^n$ measure. The assertion follows by taking the
		countable union over all such disks and all nonzero integers $j$.
	\end{proof}
	
	\begin{center}
		\begin{minipage}{0.94\linewidth}
			\centering
			\begin{tikzpicture}[x=2.65cm,y=1.04cm,>=stealth,font=\small]
				\draw[->,black!65] (-1.05,0) -- (3.1,0) node[right] {$s$};
				\draw[->,black!65] (0,0) -- (0,3.77) node[above] {$t$};
				\draw[densely dashed,black!55] (1,0) -- (1,1.4);
				\draw[densely dashed,black!55] (2,0) -- (2,1);
				\draw[linkblue,very thick,domain=-1:2.48,samples=85]
				plot (\x,{1+0.4*\x*\x});
				\draw[orange!68!black,very thick,domain=-0.48:3,samples=85]
				plot (\x,{1+0.4*(\x-2)*(\x-2)});
				\node[linkblue] at (1.88,3.23) {$\theta=0$};
				\node[orange!68!black] at (0.48,3.23) {$\theta=2\pi$};
				\fill (1,1.4) circle (1.9pt);
				\node at (1,2.13) {$\big(\pi a,F(y,\pi a)\big)$};
				\draw[thin,black!70] (1,1.92) -- (1,1.51);
				\draw (0,0.05) -- (0,-0.05) node[below] {$0$};
				\draw (1,0.05) -- (1,-0.05) node[below] {$\pi a$};
				\draw (2,0.05) -- (2,-0.05) node[below] {$2\pi a$};
			\end{tikzpicture}
			
			\smallskip
			\captionof{figure}{For fixed $y$, the two turns have profiles
				$t=F(y,s)$ and $t=F(y,s-2\pi a)$ in the plane $\zeta=t e(0)$, $t>0$.
				They meet where $|s|=|s-2\pi a|$, that is, at $s=\pi a$.}\label{fig:2-1}
		\end{minipage}
	\end{center}
	
	\section{Radial solutions of the equation at zero pitch}\label{sec:3}
	
	In this section, we study the rotational solution when $a=0$.
	Since $\mu=0$ and $B=I$ in this case, the equation for $F$ becomes
	\begin{align}\label{eqn:3-1}
		P_0(F)=\left(I-\frac{DF\otimes DF}{1+|DF|^2}\right):D^2F-\frac1F=0.
	\end{align}
	This is the symmetric minimal surface equation studied by Fouladgar
	and Simon~\cite{SME} for circles in $\R^2$. In fact, the term $1/F$
	is the curvature of the circle of radius $F$. For symmetric graphs
	on one side of a cylindrical cone, we also refer to Simon~\cite{Simon}.
	
	\subsection{The ordinary differential equation for the radial solution}
	
	Let's consider a solution of \eqref{eqn:3-1} of the form
	$F(Y)=f(r)$, where $r=|Y|$. Throughout this section, we denote
	the derivatives of $f$ with respect to $r$ by primes. For $r>0$,
	the unit vector in the radial direction is defined by $\omega=Y/r$.
	Since $r^2=\sum_iY_i^2$ and $\omega_j=Y_j/r$, we have
	\begin{align*}
		\partial_i r=\frac{Y_i}{r}=\omega_i,\qquad
		\partial_i\omega_j=\frac{\delta_{ij}}r-\frac{Y_j}{r^2}\partial_i r
		=\frac{\delta_{ij}-\omega_i\omega_j}{r}.
	\end{align*}
	By differentiating $F(Y)=f(r)$ twice, we obtain
	\begin{align*}
		\partial_j F&=f'\omega_j,\\
		\partial_i\partial_j F&=f''\omega_i\omega_j+f'\partial_i\omega_j
		=f''\omega_i\omega_j+\frac{f'}r(\delta_{ij}-\omega_i\omega_j).
	\end{align*}
	That is,
	\begin{align*}
		DF=f'\omega,\qquad
		D^2F=f''\omega\otimes\omega+\frac{f'}r(I-\omega\otimes\omega).
	\end{align*}
	If we choose an orthonormal basis whose first vector is $\omega$,
	then the two matrices in \eqref{eqn:3-1} are diagonal in this
	basis. Their diagonal entries are listed below.
	\[
	\begin{array}{c|cc}
		&\textnormal{radial direction}&\textnormal{each tangential direction}\\ \hline
		I-DF\otimes DF/(1+|DF|^2)&1/(1+f'^2)&1\\
		D^2F& f'' & f'/r
	\end{array}
	\]
	Multiplying the corresponding entries and adding them up, we obtain
	the following ordinary differential equation for $f$
	\begin{align}\label{eqn:3-2}
		\frac{f''}{1+(f')^2}+\frac{k}{r}f'=\frac1f
		\qquad\textnormal{for all }r>0.
	\end{align}
	In the notation of Dierkes and Groh~\cite[equation (5)]{dic},
	the base dimension is $k+1$ and $\alpha=1$.
	
	If $f(r)=br$ for some $b>0$, then by \eqref{eqn:3-2}, we have
	$kb/r=1/(br)$, that is, $b=1/\sqrt{k}$. The corresponding function
	$f_c(r):=r/\sqrt k$ defines the cone $|Y|^2=k|\xi|^2$ in
	$\R^{k+1}\times\R^2$, where $\xi$ denotes the last two coordinates.
	Since $f_c(0)=0$, the radius of the circle vanishes at the origin.
	We are interested in a smooth solution $f$ such that $f(0)=1$
	and $f(r)>f_c(r)$ for all $r>0$.
	
	\subsection{Existence and asymptotic behavior of the radial solution}
	
	In order to solve the linearized equation in \textbf{Section~\ref{sec:4}},
	we need a lower bound for $f(r)-rf'(r)$. On the other hand, to
	estimate the mean curvature for $a\neq 0$ in \textbf{Section~\ref{sec:5}},
	we need upper bounds for $f-f_c$ and its derivatives. We prove
	both estimates in the following lemma. For simplicity, we use
	the same notation for a function of $r$ and its radial extension
	to $\R^{k+1}$.
	
	\begin{lemma}\label{lem:3-1}
		For any $k\geq 5$, the equation \eqref{eqn:3-2} admits a solution
		$f$ with $f(0)=1$ and $f'(0)=0$ such that $Y\mapsto f(|Y|)$ is
		smooth on $\R^{k+1}$. Moreover, we have the following properties.
		\begin{enumerate}[(a)]
			\item For all $r>0$, we have
			\begin{align}\label{eqn:3-3}
				f(r)>\frac r{\sqrt{k}},\qquad 0<f'(r)<\frac1{\sqrt{k}}
				\qquad\textnormal{and}\qquad f''(r)>0.
			\end{align}
			In particular, $f\asymp\rho$.
			\item There exists a constant $c>0$ such that
			\begin{align}\label{eqn:3-4}
				h(r):=f(r)-rf'(r)\geq c\rho^{-2}
				\qquad\textnormal{for all }r\geq 0.
			\end{align}
			\item For any integer $j\geq 0$, there exists
			a constant $C_j>0$ such that
			\begin{align}\label{eqn:3-5}
				|D^j(f-f_c)(Y)|\leq C_j r^{-1-j}
				\qquad\textnormal{for all }r=|Y|\geq 1.
			\end{align}
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		(a) We apply Dierkes and Groh~\cite[Theorem 7(i), Lemmas 8 and 10]{dic}
		with base dimension $N=k+1$ and exponent $\alpha=1$. Their smooth
		even entire solution has a positive minimum at zero. Since
		$\widehat f_\lambda(r)=\lambda f(r/\lambda)$ solves the same equation
		for $\lambda>0$, we may normalize $f(0)=1$. By evenness,
		$f'(0)=0$. Whitney's theorem~\cite[Theorem 1]{Whitney} implies
		that $f(r)$ is a smooth function of $r^2$ near zero. Hence
		$Y\mapsto f(|Y|)$ is smooth there. Letting $r\downarrow0$ in
		\eqref{eqn:3-2} and using $f'(r)/r\longrightarrow f''(0)$, we obtain
		\begin{align}\label{eqn:3-6}
			(k+1)f''(0)=1,\qquad D^2 f(0)=\frac{I}{k+1}.
		\end{align}
		In particular, $P_0(f)=0$ also at $Y=0$.
		
		We need the region bounded by (C1)--(C3) in~\cite[\S3.2, Lemma 12
		and the proof of Theorem 13]{dic}. In the notation of that paper,
		$\tan\psi=f'(r)$ and $\tan\theta=f(r)/r$.
		Here $\psi$ and $\theta$ refer only to the tangent and polar
		angles of the plane curve $(r,f(r))$. Since $N\geq6$ and
		$N+\alpha=k+2\geq7$, the slope $-1/2$ used there applies.
		In fact, with $v=\sqrt k\tan\psi$, the polynomial in their
		condition (18) satisfies
		\begin{align*}
			4k\,p^1_{k+1}\left(-\tfrac12,\frac v{\sqrt k}\right)
			&=v^4-3v^3+(k-1)v^2+(12-3k)v+2k-9\\
			&=(1-v)^2(v^2-v+1)+(k-5)(1-v)(2-v)>0
		\end{align*}
		for $0<v<1$, including the case $k=5$. The three sides of the
		region are $\tan\psi=0$, $k\tan\psi\tan\theta=1$ and
		$\tan\theta=3/(2\sqrt{k})-\tan\psi/2$. Since the trajectory lies
		inside this region above the cone, we have, for every $r>0$,
		\begin{align}\label{eqn:3-7}
			0<f'(r)<\frac{r}{k f(r)},\qquad
			\frac{f(r)}r>\frac{3}{2\sqrt k}-\frac12 f'(r),
			\qquad \frac{f(r)}r>\frac1{\sqrt k}.
		\end{align}
		Consequently, $f'<1/\sqrt k$ and
		\[
		f''=(1+f'^2)\left(\frac1f-\frac{kf'}r\right)>0.
		\]
		Integrating the bound for $f'$ from zero to $r$, we obtain
		$\max\{1,r/\sqrt k\}\leq f(r)\leq1+r/\sqrt k$, and hence
		$f\asymp\rho$.
		
		\noindent (b) Let's define $d(r):=f(r)-r/\sqrt k$. By part (a),
		we have $d(r)>0$ and $d'(r)<0$ for all $r>0$. Moreover, since
		$ff'<r/k$ by \eqref{eqn:3-7}, we obtain
		\[
		(f^2-r^2/k)'=2ff'-2r/k<0.
		\]
		It follows from $f(0)=1$ that $0<f^2-r^2/k\leq 1$. Factoring
		$f^2-r^2/k=(f-f_c)(f+f_c)$, we have
		\begin{align*}
			0<d(r)=\frac{f^2-r^2/k}{f+r/\sqrt k}
			\leq\frac1{f+r/\sqrt k}\leq\frac{\sqrt k}{2r}.
		\end{align*}
		On the other hand, multiplying the middle inequality of
		\eqref{eqn:3-7} by $2r$, we obtain
		\begin{align*}
			0<2f+rf'-3r/\sqrt{k}
			=2(f-r/\sqrt k)+r(f'-1/\sqrt k)=2d+rd'.
		\end{align*}
		Since $f_c-rf_c'=0$, we have $h=d-rd'$. In particular,
		\begin{align}\label{eqn:3-8}
			(r^2d)'=r(2d+rd')>0,\qquad
			0<-rd'<2d,\qquad d\leq h=d-rd'\leq 3d.
		\end{align}
		If $r\geq 1$, then $r^2d(r)\geq d(1)$. If $0\leq r\leq 1$,
		then $d(r)\geq d(1)$ by the monotonicity of $d$. Hence
		\begin{align*}
			h(r)\geq d(r)\geq\frac{d(1)}{1+r^2}
			\qquad\textnormal{for all }r\geq 0,
		\end{align*}
		which proves \eqref{eqn:3-4}.
		
		\noindent (c) By part (b) and \eqref{eqn:3-8}, we have
		$d=O(r^{-1})$ and $d'=O(r^{-2})$. Since $f_c''=0$ and
		$kf_c'/r=1/f_c$, subtracting the equation for $f_c$ from that
		for $f$ yields
		\begin{align*}
			\frac{d''}{1+f'^2}
			=\frac1f-\frac{k}{r}f'
			=\left(\frac1f-\frac1{f_c}\right)-\frac{k}{r}(f'-f_c')
			=-\frac{d}{ff_c}-\frac{k}{r}d'.
		\end{align*}
		That is,
		\begin{align}\label{eqn:3-9}
			d''=-(1+f'^2)\left(\frac{k}{r}d'+\frac{d}{f f_c}\right).
		\end{align}
		We prove by induction that $|d^{(j)}(r)|\leq C_jr^{-1-j}$ for
		$r\geq1$. We already know this for $j=0,1$. Suppose it holds
		through order $m+1$. Since $f=f_c+d$ and $f_c=r/\sqrt k$,
		we have $f^{(i)}=O(r^{1-i})$ for $0\leq i\leq m+1$. Also,
		$(1/f)^{(i)}=O(r^{-1-i})$ for $0\leq i\leq m$. Indeed,
		$1/f\leq\sqrt k/r$, and differentiating $f(1/f)=1$ yields
		\[
		(1/f)^{(i)}=-\frac1f\sum_{j=1}^i\binom ij f^{(j)}(1/f)^{(i-j)}
		\qquad\textnormal{for }i\geq1.
		\]
		Each summand including the factor $1/f$ is
		$O(r^{-1}r^{1-j}r^{-1-i+j})=O(r^{-1-i})$ by induction on $i$.
		Writing \eqref{eqn:3-9} as $d''=-a_1d'-a_0d$, we obtain
		\begin{align*}
			a_1^{(i)}&=\left(\frac{k(1+f'^2)}r\right)^{(i)}
			=O(r^{-1-i}),\\
			a_0^{(i)}&=\left(\frac{1+f'^2}{ff_c}\right)^{(i)}
			=O(r^{-2-i})\qquad\textnormal{for }0\leq i\leq m.
		\end{align*}
		By the product rule,
		\begin{align*}
			|d^{(m+2)}|
			&\leq C_m\sum_{i=0}^m
			\left(r^{-1-i}r^{-2-m+i}+r^{-2-i}r^{-1-m+i}\right)
			\leq C'_m r^{-3-m}.
		\end{align*}
		This completes the induction. To pass to derivatives in $Y$,
		we use $D^\ell |Y|=O(r^{1-\ell})$ for $\ell\geq1$ by homogeneity
		and smoothness on the unit sphere. Each term in $D^j(d(|Y|))$
		for $j\geq1$ is a constant multiple of a contraction of
		\[
		d^{(p)}(r)\prod_{i=1}^p D^{\ell_i}|Y|,
		\qquad \ell_i\geq1,\quad \sum_{i=1}^p\ell_i=j.
		\]
		Its order is $O(r^{-1-p}r^{p-j})=O(r^{-1-j})$.
		This proves \eqref{eqn:3-5}.
	\end{proof}
	
	\begin{center}
		\begin{minipage}{0.94\linewidth}
			\centering
			\begin{tikzpicture}[x=3.45cm,y=3.4cm,>=stealth,font=\small]
				\fill[linkblue!12] (1,1) -- (1.5,0) -- (3,0)
				-- plot[domain=3:1,samples=95] (\x,{1/\x}) -- cycle;
				\draw[->,black!70] (0,0) -- (3.14,0) node[right] {$x$};
				\draw[->,black!70] (0,0) -- (0,1.25) node[above] {$v$};
				\draw[densely dashed,black!45] (0,1) -- (1,1) -- (1,0);
				\draw[linkblue,very thick,domain=1:3,samples=100]
				plot (\x,{1/\x});
				\draw[orange!68!black,very thick] (1,1) -- (1.5,0);
				\fill (1,1) circle (1.8pt) node[above right] {$(1,1)$};
				\node[linkblue] at (2.25,0.62) {$xv=1$};
				\node[orange!68!black] at (0.52,0.47) {$2x+v=3$};
				\draw[thin,orange!68!black] (0.87,0.47) -- (1.265,0.47);
				\node[linkblue] at (2.19,0.2) {admissible region};
				\draw (1,0.015) -- (1,-0.015) node[below] {$1$};
				\draw (1.5,0.015) -- (1.5,-0.015) node[below] {$3/2$};
				\draw (0.015,1) -- (-0.015,1) node[left] {$1$};
				\node[below left] at (0,0) {$0$};
			\end{tikzpicture}
			
			\smallskip
			\captionof{figure}{In the coordinates $x=\sqrt k\,f(r)/r$ and
				$v=\sqrt k\,f'(r)$, the inequalities in \eqref{eqn:3-7} read
				$x>1$ and $\max\{0,3-2x\}<v<1/x$. The cone corresponds to $(1,1)$.}\label{fig:3-1}
		\end{minipage}
	\end{center}
	
	\section{The linearized equation on the profile space}\label{sec:4}
	
	In this section, we study the solvability of the equation
	\begin{align*}
		Lu=g_0\qquad\textnormal{in }\R^{k+1},
	\end{align*}
	where $L$ is the linearized operator of $P_0$ at the solution $f$
	in \textbf{Lemma~\ref{lem:3-1}}, that is, $L=D_FP_0(f)$. For $\mu\ne0$, the term
	$\mu F^{-2}E\otimes E$ in $B$ singles out the direction $E$.
	The equation $P_\mu(F)=0$ is therefore no longer invariant under
	all rotations of $Y$. We must allow nonradial data $g_0$.
	
	In our case we shall use two positive functions. By considering
	the quotient $u/h$, where $h=f-rf'$, we prove the uniqueness of
	solutions which decay sufficiently fast at infinity. To prove
	existence, we compare solutions on balls with a multiple of
	$f^{-5/2}$. The differential inequality satisfied by $f^{-5/2}$
	will also be used in the proof of stability in \textbf{Section~\ref{sec:6}}.
	
	\subsection{A positive supersolution of the linearized equation}
	
	For any $p\in\R^{k+1}$, let's define
	$M(p):=I-p\otimes p/(1+|p|^2)$. For a function $u$ of $Y$, we
	write $p=Df$ and $q=Du$. By replacing $f$ by $f+tu$ in
	\eqref{eqn:3-1}, we have
	\[
	P_0(f+tu)=M(p+tq):(D^2f+tD^2u)-\frac1{f+tu}.
	\]
	Since $\left.\frac{d}{dt}(-1/(f+tu))\right|_{t=0}=u/f^2$,
	differentiating both sides at $t=0$ and applying the product
	rule to the first term, we obtain
	\begin{align}\label{eqn:4-1}
		Lu=M(Df):D^2u+DM(Df)[Du]:D^2f+f^{-2}u,
	\end{align}
	where
	\begin{align*}
		DM(p)[q]=-\frac{q\otimes p+p\otimes q}{1+|p|^2}
		+\frac{2(p\cdot q)\,p\otimes p}{(1+|p|^2)^2}.
	\end{align*}
	Indeed, the derivatives of $(p+tq)\otimes(p+tq)$ and $1+|p+tq|^2$
	at $t=0$ are $q\otimes p+p\otimes q$ and $2p\cdot q$, respectively.
	This proves the formula for $DM(p)[q]$ by the quotient rule.
	Moreover, if $S$ is a symmetric matrix, then
	$(q\otimes p):S=(p\otimes q):S=q\cdot Sp$. Hence we have
	\begin{align*}
		DM(p)[q]:S
		=-\frac{2q\cdot Sp}{1+|p|^2}
		+\frac{2(p\cdot q)(p\cdot Sp)}{(1+|p|^2)^2}.
	\end{align*}
	In particular, by taking $S=D^2f$ and $q=Du$, we see that the
	second term in \eqref{eqn:4-1} involves only the first derivatives
	of $u$. On the other hand, for any $\xi\in\R^{k+1}$, the
	Cauchy--Schwarz inequality implies that
	\begin{align*}
		\frac{|\xi|^2}{1+|p|^2}
		\leq \xi\cdot M(p)\xi
		=|\xi|^2-\frac{(p\cdot\xi)^2}{1+|p|^2}
		\leq |\xi|^2.
	\end{align*}
	Since $|Df|\leq 1/\sqrt k$ by \eqref{eqn:3-3}, we obtain
	\begin{align*}
		\frac{k}{k+1}I\leq M(Df)\leq I\qquad\textnormal{in }\R^{k+1}.
	\end{align*}
	In particular, $L$ is uniformly elliptic.
	
	We claim that the function $h$ in \eqref{eqn:3-4} satisfies $Lh=0$.
	In fact, for any $\lambda>0$, we consider the function
	$\widehat f_\lambda(Y)=\lambda f(Y/\lambda)$. Since
	$D\widehat f_\lambda(Y)=Df(Y/\lambda)$ and
	$D^2\widehat f_\lambda(Y)=\lambda^{-1}D^2f(Y/\lambda)$, we have
	\begin{align*}
		P_0(\widehat f_\lambda)(Y)&=\lambda^{-1}P_0(f)(Y/\lambda)=0,\\
		\partial_\lambda \widehat f_\lambda(Y)
		&=f(Y/\lambda)-(Y/\lambda)\cdot Df(Y/\lambda).
	\end{align*}
	Differentiating the equation $P_0(\widehat f_\lambda)=0$ with respect to
	$\lambda$ at $\lambda=1$ and using \eqref{eqn:3-4}, we obtain
	\begin{align}\label{eqn:4-2}
		Lh=0,\qquad h=f-Y\cdot Df=f-rf'>0.
	\end{align}
	
	To see how fast a solution $u$ should decay at infinity, let's
	consider the linearized operator $L_c=D_FP_0(f_c)$ at the cone
	$f_c(r)=r/\sqrt{k}$. For $Y\ne0$ and $\omega=Y/r$, we have
	\begin{align*}
		Df_c=\frac{\omega}{\sqrt k},\qquad
		D^2 f_c=\frac{I-\omega\otimes\omega}{\sqrt k\,r},\qquad
		M(Df_c)=I-\frac{\omega\otimes\omega}{k+1}.
	\end{align*}
	Since $D^2f_c\,Df_c=0$, by the above formula for $DM(p)[q]:S$,
	we have $DM(Df_c)[Du]:D^2f_c=0$. Moreover, $\omega$ is constant
	along each ray, which implies that
	$\partial_{rr}u(r\omega)=(\omega\otimes\omega):D^2u(r\omega)$.
	By \eqref{eqn:4-1} with $f$ replaced by $f_c$, we obtain
	\[
	L_c u=\Delta u-\frac{1}{k+1}u_{rr}+\frac{k}{r^2}u.
	\]
	In polar coordinates, the Euclidean metric and the volume element
	are $dr^2+r^2g_{\Sph^k}$ and $r^k\,dr\,d\omega$, respectively.
	It follows that
	\begin{align*}
		\Delta u
		&=\frac1{r^k}\partial_r(r^ku_r)+\frac1{r^2}\Delta_{\Sph^k}u\\
		&=u_{rr}+\frac{k}{r}u_r+\frac1{r^2}\Delta_{\Sph^k}u.
	\end{align*}
	Combining the above two equalities, we have
	\begin{align}\label{eqn:4-3}
		L_c=\frac{k}{k+1}\partial_{rr}+\frac{k}{r}\partial_r
		+\frac1{r^2}(\Delta_{\Sph^k}+k).
	\end{align}
	Here we use the convention that the eigenvalues of
	$\Delta_{\Sph^k}$ are nonpositive. For any $\beta\in\R$, since
	$r^{-\beta}$ is a radial function, by \eqref{eqn:4-3} we have
	\begin{align*}
		L_c(r^{-\beta})=\frac{k}{k+1}\beta(\beta+1)r^{-\beta-2}
		-\frac{k}{r}\beta r^{-\beta-1}
		+\frac{k}{r^2}r^{-\beta},
	\end{align*}
	that is,
	\begin{align}\label{eqn:4-4}
		L_c(r^{-\beta})=\frac{k}{k+1}
		\big(\beta^2-k\beta+k+1\big)r^{-\beta-2}.
	\end{align}
	If $u(Y)=O(r^{-\beta})$ as $r\longrightarrow\infty$, then
	\eqref{eqn:3-4} implies that $u/h=O(r^{2-\beta})$. In particular,
	if $\beta>2$, then $\displaystyle\lim_{|Y|\longrightarrow\infty}u(Y)/h(Y)=0$,
	which will allow us to apply the maximum principle to the quotient
	$u/h$. We also want $L_c(r^{-\beta})<0$. Since
	\[
	\beta^2-k\beta+k+1=(\beta-2)(\beta-3)-(k-5)(\beta-1)
	\]
	and $k\geq 5$, we have $\beta^2-k\beta+k+1<0$ for all
	$2<\beta<3$. In the following, we take $\tau=5/2$ and consider
	the function $\psi=f^{-\tau}$. By \textbf{Lemma~\ref{lem:3-1}}, $\psi$
	is smooth at the origin and $\psi\asymp r^{-\tau}$ for $r\geq 1$.
	We show that $L\psi<0$ on the whole space.
	
	\begin{lemma}\label{lem:4-1}
		If $\tau=5/2$ and $\psi=f^{-\tau}$, then we have
		\begin{align}\label{eqn:4-5}
			L\psi\leq
			\frac{\tau^2-k\tau+k+1}{k+1}\,f^{-\tau-2}
			\leq -\frac1{24} f^{-\tau-2}\qquad\textnormal{in }\R^{k+1}.
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Since $\psi$ is radial, it suffices to compute $Lu$ for a radial
		function $u$. By replacing $f$ by $f+tu$ in the equation
		\eqref{eqn:3-2} and differentiating the first term, we have
		\begin{align*}
			\left.\frac{d}{dt}\frac{f''+tu''}{1+(f'+tu')^2}\right|_{t=0}
			=\frac{u''}{1+f'^2}-\frac{2f'f''u'}{(1+f'^2)^2}.
		\end{align*}
		The derivatives of $k(f'+tu')/r$ and $-1/(f+tu)$ at $t=0$
		are $ku'/r$ and $u/f^2$, respectively. Hence, for all $r>0$,
		\begin{align*}
			Lu=\frac{u''}{1+f'^2}+\frac{k}{r}u'
			-\frac{2f'f''}{(1+f'^2)^2}u'+\frac{u}{f^2}.
		\end{align*}
		By the definition of $\psi$, we have
		\begin{align*}
			\psi'=-\tau f^{-\tau-1}f',\qquad
			\psi''=\tau(\tau+1)f^{-\tau-2}f'^2-\tau f^{-\tau-1}f''.
		\end{align*}
		Substituting these expressions into the formula for $Lu$ with
		$u=\psi$ and multiplying both sides by $f^{\tau+2}$, we obtain
		\begin{align*}
			f^{\tau+2}L\psi
			&=\frac{\tau(\tau+1)f'^2-\tau ff''}{1+f'^2}
			-\frac{k\tau ff'}r+\frac{2\tau ff'^2f''}{(1+f'^2)^2}+1\\
			&=1-\tau f\left(\frac{f''}{1+f'^2}+\frac{k}{r}f'\right)
			+\frac{\tau f'^2}{1+f'^2}
			\left(\tau+1+\frac{2ff''}{1+f'^2}\right)\\
			&=1-\tau+\frac{\tau f'^2}{1+f'^2}
			\left(\tau+3-\frac{2kff'}r\right).
		\end{align*}
		In the last equality we used \eqref{eqn:3-2}, that is,
		\begin{align*}
			f\left(\frac{f''}{1+f'^2}+\frac{k}{r}f'\right)=1,\qquad
			\frac{ff''}{1+f'^2}=1-\frac{kff'}r.
		\end{align*}
		For $v=\sqrt k\,f'(r)$, by
		\eqref{eqn:3-3}, we have $0<v<1$ and
		\begin{align*}
			\frac{kff'}r=\frac{\sqrt k\,f}r\,v\geq v,\qquad
			\frac{f'^2}{1+f'^2}=\frac{v^2}{k+v^2}\qquad\textnormal{for all }r>0.
		\end{align*}
		Since $kff'/r$ has a negative coefficient in the last expression
		for $f^{\tau+2}L\psi$, we obtain
		\begin{align*}
			f^{\tau+2}L\psi\leq 1-\tau+\tau B_\tau(v),\qquad
			B_\tau(v)=\frac{v^2(\tau+3-2v)}{k+v^2}.
		\end{align*}
		For $0\leq v\leq1$, we have
		\begin{align*}
			(\tau+1)-v(\tau+3-2v)&=(1-v)(\tau+1-2v)\geq0,\\
			k+v^2-(k+1)v&=(1-v)(k-v)\geq0.
		\end{align*}
		Consequently,
		\[
		B_\tau(v)\leq\frac{(\tau+1)v}{k+v^2}
		\leq\frac{\tau+1}{k+1}.
		\]
		Since $\tau=5/2$ and $k\geq5$, we obtain
		\begin{align*}
			f^{\tau+2}L\psi
			&\leq 1-\tau+\frac{\tau(\tau+1)}{k+1}
			=\frac{\tau^2-k\tau+k+1}{k+1}\\
			&=-\frac32+\frac{35}{4(k+1)}
			\leq-\frac32+\frac{35}{24}=-\frac1{24}.
		\end{align*}
		
		This proves \eqref{eqn:4-5} for all $r>0$. By the continuity of
		$L\psi$ at the origin, the same inequality holds for $r=0$.
	\end{proof}
	
	\subsection{Weighted H\"older spaces and the rescaled equation}
	
	In this subsection, we introduce the weighted H\"older spaces in
	which we solve $Lu=g_0$. For the general Fredholm theory in
	weighted spaces, we refer to Lockhart and McOwen~\cite{LM85}.
	Fakhi and Pacard~\cite{FakP} used similar H\"older spaces on a
	catenoidal end.
	
	Throughout this section, we fix $0<\alpha<1$ and denote by $B_s$
	the ball of radius $s$ centered at the origin in $\R^{k+1}$.
	To estimate $u$ on annuli of different radii, we shall consider
	$u(Rx)$ on the following two fixed annuli
	\begin{align*}
		\mathcal A=\{1\leq |x|\leq 4\},\qquad
		\mathcal A'=\{1/2\leq|x|\leq 8\}.
	\end{align*}
	For any function $w$ on $D\subseteq\R^{k+1}$, the H\"older
	seminorm of $w$ is defined by
	\begin{align*}
		[w]_{\alpha;D}=\sup_{\substack{x,x'\in D\\x\ne x'}}
		\frac{|w(x)-w(x')|}{|x-x'|^\alpha}.
	\end{align*}
	For any nonnegative integer $j$, we use the norm
	\begin{align*}
		\|w\|_{C^{j,\alpha}(D)}
		=\sum_{i=0}^j\sup_D |D^i w|+[D^jw]_{\alpha;D},
		\qquad D^0 w=w.
	\end{align*}
	Here $D^i w$ denotes the array of derivatives of order $i$, and
	$|D^i w|$ denotes its Euclidean norm. For a closed ball or either
	annulus above and $i<j$, we have
	\begin{align*}
		[D^iw]_{\alpha;D}\leq
		(1+\pi/2)\operatorname{diam}(D)^{1-\alpha}\sup_D|D^{i+1}w|.
	\end{align*}
	In a ball we integrate along the line segment. In an annulus, for
	$|x|=s\leq t=|x'|$ and angle $\gamma\in[0,\pi]$, we join the points
	by a circular arc of radius $s$ and a radial segment. Since
	\[
	|x-x'|^2=(t-s)^2+4st\sin^2(\gamma/2),\qquad
	\sin(\gamma/2)\geq\gamma/\pi,
	\]
	the length $t-s+s\gamma$ is at most $(1+\pi/2)|x-x'|$.
	The estimate follows by integration and division by $|x-x'|^\alpha$.
	
	For $\beta\in\R$ and $u\in C^{j,\alpha}_{\rm loc}(\R^{k+1})$,
	let's define
	\begin{align}\label{eqn:4-6}
		\|u\|_{j,\alpha;-\beta}
		:=\|u\|_{C^{j,\alpha}(\overline B_4)}
		+\sup_{R=2^\ell,\ \ell\in\mathbb N_0}
		R^\beta\|u(R\,\cdot)\|_{C^{j,\alpha}(\mathcal A)}.
	\end{align}
	We denote by $C^{j,\alpha}_{-\beta}$ the space of all such $u$
	satisfying $\|u\|_{j,\alpha;-\beta}<\infty$.
	
	For $R=1,2,4,\ldots$, the annuli
	$R\mathcal A=\{R\leq |Y|\leq 4R\}$ overlap. By the chain rule
	and the change of variables $Y=Rx$, $Y'=Rx'$, we have
	\begin{align*}
		\sup_{\mathcal A}|D_x^i[u(Rx)]|
		&=R^i\sup_{R\mathcal A}|D^iu|,\\
		{}[D_x^j(u(R\,\cdot))]_{\alpha;\mathcal A}
		&=R^{j+\alpha}[D^ju]_{\alpha;R\mathcal A}.
	\end{align*}
	
	We claim that $C^{j,\alpha}_{-\beta}$ is a Banach space.
	In fact, if $\{u_m\}$ is a Cauchy sequence in $C^{j,\alpha}_{-\beta}$,
	then it converges in $C^{j,\alpha}$ on $\overline B_4$ and on
	each $R\mathcal A$ by the completeness of the usual H\"older
	spaces. Since the limits agree on the intersections and the
	interiors cover $\R^{k+1}$, we obtain a function
	$u\in C^{j,\alpha}_{\rm loc}(\R^{k+1})$. For any $\varepsilon>0$,
	there exists some $N$ such that
	$\|u_m-u_l\|_{j,\alpha;-\beta}\leq\varepsilon$ for all $m,l\geq N$.
	For each fixed $R=2^\ell$ and $m\geq N$, letting
	$l\longrightarrow\infty$, we have
	\begin{align*}
		\|u_m-u\|_{C^{j,\alpha}(\overline B_4)}
		+R^\beta\|(u_m-u)(R\,\cdot)\|_{C^{j,\alpha}(\mathcal A)}
		\leq\varepsilon.
	\end{align*}
	Taking the supremum over $\ell\in\mathbb N_0$, we obtain
	$\|u_m-u\|_{j,\alpha;-\beta}\leq\varepsilon$ for all $m\geq N$.
	This proves the claim.
	
	In applying the interior Schauder estimate, we shall also use
	\eqref{eqn:4-6} with $\mathcal A$ replaced by $\mathcal A'$.
	We show that the two norms are equivalent. Since
	$\mathcal A\subseteq\mathcal A'$, it suffices to estimate the
	norm on $\mathcal A'$ by the one in \eqref{eqn:4-6}. We have
	\begin{align*}
		\mathcal A'=\tfrac12\mathcal A\cup\mathcal A\cup2\mathcal A.
	\end{align*}
	If $x,x'\in\mathcal A'$ and $|x-x'|<1/2$, then both points lie
	in one of the three annuli. If $|x-x'|\geq 1/2$, then the
	H\"older quotient of a function $w$ is bounded by
	$2^{1+\alpha}\sup_{\mathcal A'}|w|$. Applying these observations
	to $w=D_x^j[u(Rx)]$, we need only consider the radii $R/2$, $R$
	and $2R$. The factors in the norm differ by fixed powers of two.
	When $R=1$, we use $\tfrac12\mathcal A\subseteq\overline B_4$
	for the smallest annulus. This proves the equivalence of the norms.
	
	For any $Y$ with $|Y|\geq 1$, there exists some $R=2^\ell$ such
	that $R\leq |Y|<2R$. Since $x=Y/R\in\mathcal A$ and $\rho(Y)\asymp R$,
	by \eqref{eqn:4-6} we have
	\begin{align*}
		|D^iu(Y)|=R^{-i}|D_x^i[u(Rx)]|
		\leq R^{-\beta-i}\|u\|_{j,\alpha;-\beta}.
	\end{align*}
	If $|Y|<1$, then $1\leq\rho\leq\sqrt2$ and we use the norm on
	$\overline B_4$. Combining the two cases, for all $Y\in\R^{k+1}$
	we obtain
	\begin{align}\label{eqn:4-7}
		|D^i u(Y)|\leq C\|u\|_{j,\alpha;-\beta}\rho^{-\beta-i}
		\qquad\textnormal{for }0\leq i\leq j.
	\end{align}
	By \eqref{eqn:4-4}, $L_c$ maps a power $r^{-\beta}$ to a
	multiple of $r^{-\beta-2}$. For this reason, the spaces
	$\mathcal X$ and $\mathcal Y$ are defined by
	\begin{align}\label{eqn:4-8}
		\mathcal X=C^{2,\alpha}_{-\tau},\qquad
		\mathcal Y=C^{0,\alpha}_{-\tau-2},\qquad \tau=\frac52.
	\end{align}
	
	In order to estimate $Lu$ in $\mathcal Y$, we consider the
	equation satisfied by $u(Rx)$. For any positive $C^2$ function $F$
	and $R>0$, the rescaled function is defined by
	$F_R(x)=R^{-1}F(Rx)$. In particular, for the dilation used in
	\eqref{eqn:4-2}, we have $f_R(x)=\widehat f_{1/R}(x)$.
	By direct computation, we have
	\begin{align*}
		DF_R(x)=DF(Rx),\qquad D^2F_R(x)=R D^2F(Rx),\qquad
		\frac{\mu/R^2}{F_R(x)^2}=\frac{\mu}{F(Rx)^2}.
	\end{align*}
	Hence $B$ and $W$ evaluated at $(\mu/R^2,F_R)$ and $x$ coincide
	with $B$ and $W$ evaluated at $(\mu,F)$ and $Rx$, respectively.
	In particular, the second order term in \eqref{eqn:2-2} is
	multiplied by $R$. For the other two terms, we have
	\begin{align*}
		\frac{1}{F_R(x)}=\frac{R}{F(Rx)},\qquad
		\frac{(\mu/R^2)(F_R)_z(x)^2}{F_R(x)^3}
		=R\,\frac{\mu F_z(Rx)^2}{F(Rx)^3}.
	\end{align*}
	By the definition of $P_\mu$, it follows that
	\begin{align}\label{eqn:4-9}
		R P_\mu(F)(Rx)=P_{\mu/R^2}(F_R)(x).
	\end{align}
	If $\mu=0$ and $F=f+tu$, then
	$(f+tu)_R=f_R+tR^{-1}u(R\,\cdot)$. Differentiating
	\eqref{eqn:4-9} with respect to $t$ at $t=0$, we obtain
	\[
	R(Lu)(Rx)=D_FP_0(f_R)[R^{-1}u(R\,\cdot)](x).
	\]
	By the linearity of $D_FP_0(f_R)$, we have
	\begin{align}\label{eqn:4-10}
		L_R[u(R\,\cdot)]=R^2(Lu)(R\,\cdot),\qquad L_R=D_FP_0(f_R).
	\end{align}
	
	We shall show that the $C^{0,\alpha}(\mathcal A')$ norms of the
	coefficients of $L_R$ are bounded independently of $R\geq 1$.
	Since $R^{-1}f_c(Rx)=f_c(x)$, we have
	$e_R(x):=f_R(x)-f_c(x)=R^{-1}(f-f_c)(Rx)$. By
	\eqref{eqn:3-5}, for all $x\in\mathcal A'$ and $0\leq j\leq 3$,
	we obtain
	\begin{align*}
		|D^j(f_R-f_c)(x)|\leq C R^{j-1}(R|x|)^{-1-j}\leq C'R^{-2}
		\qquad\textnormal{for all }R\geq 2.
	\end{align*}
	By the preceding estimate on paths in $\mathcal A'$,
	\[
	[D^2e_R]_{\alpha;\mathcal A'}
	\leq (1+\pi/2)\operatorname{diam}(\mathcal A')^{1-\alpha}
	\sup_{\mathcal A'}|D^3e_R|\leq C R^{-2}.
	\]
	Since $f_R(x)\geq f_c(x)=|x|/\sqrt k$, for all $R\geq1$ we obtain
	\begin{align}\label{eqn:4-11}
		\|f_R-f_c\|_{C^{2,\alpha}(\mathcal A')}\leq C R^{-2},\qquad
		\inf_{\mathcal A'} f_R\geq\frac1{2\sqrt k},
	\end{align}
	where for $1\leq R\leq 2$ we used smoothness in $(R,x)$ on the
	compact set $[1,2]\times\mathcal A'$ and $1\leq4R^{-2}$.
	
	By \eqref{eqn:4-1}, the coefficients of $L_R$ are $M(Df_R)$,
	the contraction of $DM(Df_R)$ with $D^2f_R$, and $f_R^{-2}$.
	The desired bounds follow from \eqref{eqn:4-11}. Moreover, since
	$Df_R(x)=Df(Rx)$, the ellipticity constants are independent of $R$.
	
	In particular, we have $\psi\in\mathcal X$. Indeed, since
	$R^\tau\psi(Rx)=f_R(x)^{-\tau}$, by the chain rule and the
	positive lower bound in \eqref{eqn:4-11}, we obtain
	\begin{align*}
		R^\tau\|\psi(R\,\cdot)\|_{C^{2,\alpha}(\mathcal A')}
		=\|f_R^{-\tau}\|_{C^{2,\alpha}(\mathcal A')}\leq C
		\qquad\textnormal{for all }R\geq 1.
	\end{align*}
	The assertion follows from \eqref{eqn:4-6} and the smoothness
	of $\psi$ on $\overline B_4$.
	
	\subsection{Solvability of the linearized equation}
	
	Agudelo and Rizzi~\cite[Theorem 1.3]{ARFred} proved a solvability
	theorem for the Jacobi equation on an asymptotically conical
	hypersurface, where the H\"older seminorms are taken on unit
	geodesic balls. In our case we need estimates on the rescaled
	annuli in \eqref{eqn:4-6}. By \textbf{Lemma~\ref{lem:4-1}} and the
	interior Schauder estimate, we obtain the following result.
	
	\begin{proposition}\label{prop:4-1}
		For the spaces $\mathcal X$ and $\mathcal Y$ defined in
		\eqref{eqn:4-8}, the operator $L:\mathcal X\longrightarrow\mathcal Y$
		is a bounded isomorphism. More precisely, for any $g_0\in\mathcal Y$, there
		exists a unique solution $u\in\mathcal X$ of the equation
		\begin{align*}
			Lu=g_0\qquad\textnormal{in }\R^{k+1}.
		\end{align*}
		Moreover, there exists some constant $C>0$ independent of $g_0$
		such that $\|u\|_{\mathcal X}\leq C\|g_0\|_{\mathcal Y}$.
	\end{proposition}
	
	\begin{proof}
		For any $u\in\mathcal X$, we apply the inequality
		\[
		[vw]_\alpha\leq\sup|v|[w]_\alpha+\sup|w|[v]_\alpha
		\]
		to each coefficient of $L_R$ and the corresponding derivative of
		$u(R\,\cdot)$. By \eqref{eqn:4-10} and the uniform estimates on
		the coefficients of $L_R$, we have
		\begin{align*}
			R^{\tau+2}\|(Lu)(R\,\cdot)\|_{C^{0,\alpha}(\mathcal A)}
			&=R^\tau\|L_R[u(R\,\cdot)]\|_{C^{0,\alpha}(\mathcal A)}\\
			&\leq C R^\tau\|u(R\,\cdot)\|_{C^{2,\alpha}(\mathcal A)}.
		\end{align*}
		By applying the same inequality to \eqref{eqn:4-1} on
		$\overline B_4$ and using \eqref{eqn:4-6}, we obtain
		$\|Lu\|_{\mathcal Y}\leq C\|u\|_{\mathcal X}$. To show that
		$L$ has a bounded inverse, we shall prove three claims.
		
		\noindent\textbf{Claim I.} If $u\in\mathcal X$ satisfies $Lu=0$
		in $\R^{k+1}$, then $u\equiv0$.
		
		We write $L=a^{ij}\partial_{ij}+b^i\partial_i+f^{-2}$, where
		we sum over repeated indices. Since $f^{-2}>0$, we cannot apply
		the usual minimum principle directly to $L$. To eliminate the
		term of order zero, we consider $L(hv)$. By the product rule
		and the symmetry $a^{ij}=a^{ji}$, we have
		\begin{align*}
			L(hv)=h(a^{ij}\partial_{ij}v+b^i\partial_i v)
			+2a^{ij}(\partial_jh)\partial_i v+vLh.
		\end{align*}
		Since $Lh=0$ and $h>0$ by \eqref{eqn:4-2}, dividing both sides
		by $h$ and using $\partial_jh/h=\partial_j\log h$, we obtain
		\begin{align}\label{eqn:4-12}
			\mathcal L v:=h^{-1}L(hv)
			=a^{ij}\partial_{ij}v+
			(b^i+2a^{ij}\partial_j\log h)\partial_i v.
		\end{align}
		On every closed ball, $\mathcal L$ is uniformly elliptic, has
		smooth coefficients and has no term of order zero. In particular,
		if $Lw\leq0$ in $B_T$ and $w\geq0$ on $\partial B_T$, then
		\begin{align*}
			\mathcal L(w/h)=Lw/h\leq0\quad\textnormal{in } B_T,\qquad
			w/h\geq0\quad\textnormal{on }\partial B_T.
		\end{align*}
		By the minimum principle~\cite[Theorem 3.1]{GT}, we have
		$w/h\geq0$ in $B_T$. Since $h>0$, we obtain $w\geq0$ in $B_T$.
		
		If $Lu=0$ in $B_T$, then $\mathcal L(\pm u/h)=0$. Applying the
		maximum principle to both signs, we obtain, for $u\in\mathcal X$
		and $T\geq1$,
		\begin{align*}
			\sup_{B_T}\frac{|u|}{h}
			\leq \sup_{\partial B_T}\frac{|u|}{h}
			\leq C\|u\|_{\mathcal X}T^{2-\tau}.
		\end{align*}
		Here we used $h\geq c\rho^{-2}$ from \eqref{eqn:3-4} and
		$|u|\leq C\|u\|_{\mathcal X}\rho^{-\tau}$ from \eqref{eqn:4-7}. For any fixed
		$Y\in\R^{k+1}$, taking $T>|Y|$ and letting $T\longrightarrow\infty$,
		we obtain $u(Y)=0$ since $2-\tau=-1/2$. This proves \textbf{Claim I}.
		
		\noindent\textbf{Claim II.} For any $g_0\in\mathcal Y$, there
		exists a solution $u\in C^{2,\alpha}_{\rm loc}(\R^{k+1})$ of
		$Lu=g_0$ such that
		\begin{align*}
			|u(Y)|\leq C\|g_0\|_{\mathcal Y}\rho(Y)^{-\tau}
			\qquad\textnormal{for all }Y\in\R^{k+1}.
		\end{align*}
		
		The constant $M_0$ is defined by
		\[
		M_0=\sup_Y f(Y)^{\tau+2}|g_0(Y)|.
		\]
		Since $f\asymp\rho$, by \eqref{eqn:4-7} we have
		$M_0\leq C\|g_0\|_{\mathcal Y}$.
		For each positive integer $j$, we consider the following Dirichlet
		problem
		\[
		\begin{cases}
			\mathcal L v_j=g_0/h &\textnormal{in } B_j,\\
			v_j=0 &\textnormal{on }\partial B_j.
		\end{cases}
		\]
		Since $\min_{\overline B_j}h>0$, we have
		$g_0/h\in C^{0,\alpha}(\overline B_j)$. By the existence theorem
		for the Dirichlet problem~\cite[Theorem 6.14]{GT}, there exists a
		solution $v_j\in C^{2,\alpha}(\overline B_j)$. It follows from
		\eqref{eqn:4-12} that $u_j=hv_j$ satisfies
		\begin{align*}
			Lu_j=h\mathcal L v_j=g_0\quad\textnormal{in }B_j,\qquad
			u_j=0\quad\textnormal{on }\partial B_j.
		\end{align*}
		
		We claim that $|u_j|\leq24M_0\psi$ in $B_j$ for every $j$.
		Indeed, by \eqref{eqn:4-5}, we have
		$L(24M_0\psi)\leq-M_0f^{-\tau-2}$. Since
		$|g_0|\leq M_0 f^{-\tau-2}$, we obtain
		\[
		\begin{cases}
			L(24M_0\psi\pm u_j)\leq-M_0 f^{-\tau-2}\pm g_0\leq0
			&\textnormal{in } B_j,\\
			24M_0\psi\pm u_j\geq0 &\textnormal{on }\partial B_j.
		\end{cases}
		\]
		By the comparison argument in the proof of \textbf{Claim I}, we have
		$-24M_0\psi\leq u_j\leq24M_0\psi$ in $B_j$. In particular, for
		all $Y\in B_j$ we have
		\begin{align}\label{eqn:4-13}
			|u_j(Y)|\leq 24 M_0 f(Y)^{-\tau}
			\leq C\|g_0\|_{\mathcal Y}\rho(Y)^{-\tau}.
		\end{align}
		
		To pass to the limit, we compare two solutions. If $\ell>j>2T$
		and $T\geq1$, then $w=u_\ell-u_j$ satisfies $Lw=0$ in $B_j$
		and $w=u_\ell$ on $\partial B_j$. Since $\mathcal L(w/h)=0$,
		by the maximum principle, \eqref{eqn:4-13} and \eqref{eqn:3-4}, we have
		\begin{align*}
			\sup_{B_j}\frac{|u_\ell-u_j|}{h}
			&\leq\sup_{\partial B_j}\frac{|u_\ell|}{h}
			\leq C\|g_0\|_{\mathcal Y}(1+j^2)^{(2-\tau)/2}
			\leq C\|g_0\|_{\mathcal Y}j^{-1/2}.
		\end{align*}
		By the interior Schauder estimate~\cite[Corollary 6.3]{GT} for
		the homogeneous equation on $B_{2T}$, we obtain
		\begin{align*}
			\|u_\ell-u_j\|_{C^{2,\alpha}(\overline B_T)}
			&\leq C_T\sup_{B_{2T}}|u_\ell-u_j|\\
			&\leq C_T\big(\sup_{B_{2T}}h\big)\|g_0\|_{\mathcal Y}j^{-1/2}.
		\end{align*}
		Here $C_T$ is independent of $j$ and $\ell$. Hence the sequence
		converges in $C^{2,\alpha}(\overline B_T)$ for every fixed $T$.
		The limits agree on all intersections and define a function
		$u\in C^{2,\alpha}_{\rm loc}(\R^{k+1})$. Passing to the limit in
		$Lu_j=g_0$ and \eqref{eqn:4-13} proves \textbf{Claim II}.
		
		\noindent\textbf{Claim III.} The solution $u$ in \textbf{Claim II} belongs
		to $\mathcal X$ and satisfies
		$\|u\|_{\mathcal X}\leq C\|g_0\|_{\mathcal Y}$.
		
		Since the constant $C_T$ in the above Schauder estimate may
		depend on $T$, we need an estimate which is uniform on the
		rescaled annuli. For any $R=2^\ell$, $\ell\in\mathbb N_0$, by
		\eqref{eqn:4-10} the function $w_R(x)=u(Rx)$ satisfies
		\begin{align*}
			L_R w_R(x)=R^2g_0(Rx)\qquad\textnormal{for all }x\in\mathcal A'.
		\end{align*}
		Since $\operatorname{dist}(\mathcal A,\partial\mathcal A')=1/2$
		and the estimates on the coefficients and the ellipticity constants
		of $L_R$ are independent of $R$, by the interior Schauder estimate
		we obtain
		\begin{align*}
			\|u(R\,\cdot)\|_{C^{2,\alpha}(\mathcal A)}
			&\leq C\left(\|u(R\,\cdot)\|_{C^0(\mathcal A')}
			+R^2\|g_0(R\,\cdot)\|_{C^{0,\alpha}(\mathcal A')}\right)\\
			&\leq C\left(R^{-\tau}+R^2 R^{-\tau-2}\right)\|g_0\|_{\mathcal Y}.
		\end{align*}
		In the last inequality, we used \textbf{Claim II} and
		$\rho(Rx)\geq R/2$ for all $x\in\mathcal A'$ to estimate the
		first term. The estimate for the second term follows from
		\eqref{eqn:4-6} with $\mathcal A$ replaced by $\mathcal A'$.
		Multiplying both sides by $R^\tau$ and taking the supremum over
		$\ell\in\mathbb N_0$, we obtain
		\begin{align*}
			\sup_{R=2^\ell,\ \ell\in\mathbb N_0}
			R^\tau\|u(R\,\cdot)\|_{C^{2,\alpha}(\mathcal A)}
			\leq C\|g_0\|_{\mathcal Y}.
		\end{align*}
		On the other hand, by the same interior estimate, we have
		\begin{align*}
			\|u\|_{C^{2,\alpha}(\overline B_4)}
			\leq C\big(\|u\|_{C^0(\overline B_8)}
			+\|g_0\|_{C^{0,\alpha}(\overline B_8)}\big)
			\leq C'\|g_0\|_{\mathcal Y},
		\end{align*}
		where we used the fact that $\overline B_4$ and $2\mathcal A$
		cover $\overline B_8$ with overlap. By the definition of
		$\mathcal X$, these two estimates prove \textbf{Claim III}.
		
		By \textbf{Claims II and III}, for each $g_0\in\mathcal Y$ there exists
		a solution $u\in\mathcal X$ of $Lu=g_0$, and by \textbf{Claim I} this
		solution is unique. The estimate in \textbf{Claim III} proves the
		boundedness of $L^{-1}$. In particular, since $\tau=5/2$, for
		data $g_0\in\mathcal Y$ of order $O(r^{-9/2})$ we have
		$u(Y)=O(r^{-5/2})$ as $r\longrightarrow\infty$.
	\end{proof}
	
	\section{Solving the equation with nonzero pitch}\label{sec:5}
	
	In this section, we prove the existence of a positive solution of
	the equation $P_\mu(F)=0$ for $|\mu|$ sufficiently small. Recall that
	$P_0(f)=0$. If we look for a solution of the form $F=f+U$ with
	$U\in\mathcal X$, then $LU=O(r^{-9/2})$ as $r\longrightarrow\infty$.
	On the other hand, by \eqref{eqn:2-2}, the derivative with respect
	to $\mu$ at $\mu=0$ contains a term of order $r^{-3}$. To cancel
	this term, we will find a function $Q$ of order $r^{-1}$ and
	consider solutions of the form $F=f+\mu Q+U$.
	
	\subsection{Construction of the function \texorpdfstring{$Q$}{Q}}
	
	For any fixed positive function $F$ of class $C^2$, let's define
	\begin{align*}
		\dot P_0(F):=\left.\frac{\partial}{\partial\mu}P_\mu(F)\right|_{\mu=0}.
	\end{align*}
	We denote $(1+1/k)^{1/2}$ by $c_*$ and $\omega\cdot E$ by $\omega_z$.
	Since $P_0(f_c)=0$ for all $Y\ne0$, we would like to find a
	function $Q_c$ such that the derivative of $P_\mu(f_c+\mu Q_c)$
	with respect to $\mu$ vanishes at $\mu=0$. We differentiate on
	any fixed annulus $0<r_1\leq r\leq r_2$. There $f_c$ has a positive
	lower bound, so $f_c+\mu Q_c$ and $W^2$ are positive for all
	sufficiently small $|\mu|$. By the chain rule, we have
	\begin{align*}
		\left.\frac{d}{d\mu}P_\mu(f_c+\mu Q_c)\right|_{\mu=0}
		=\dot P_0(f_c)+D_FP_0(f_c)[Q_c]
		=\dot P_0(f_c)+L_cQ_c.
	\end{align*}
	Hence it suffices to solve $L_cQ_c=-\dot P_0(f_c)$ for $r>0$.
	We compute the right hand side of this equation.
	
	We only need the derivative at $F=f_c$. For $p=DF$ and $K=D^2F$,
	we have
	\begin{align*}
		p=\frac{\omega}{\sqrt k},\qquad K=\frac{I-\omega\otimes\omega}{\sqrt k\,r},
		\qquad Kp=0,\qquad \tr K=\frac1F.
	\end{align*}
	Since $Bp=p+\mu F_zE/F^2$, the terms containing $Kp$ vanish and
	\begin{align*}
		B:K&=\frac1F+\frac{\mu F_{zz}}{F^2},\\
		(Bp\otimes Bp):K&=Bp\cdot K Bp=\frac{\mu^2F_z^2F_{zz}}{F^4}.
	\end{align*}
	By \eqref{eqn:2-2} and $W^2=c_*^2+\mu F_z^2/F^2$, we obtain
	\begin{align*}
		P_\mu(f_c)
		&=\frac{\mu F_{zz}}{F^2}\left(1-\frac{\mu F_z^2}{F^2W^2}\right)
		-\frac{\mu F_z^2}{F^3W^2}
		=\frac{\mu}{W^2}\left(\frac{c_*^2F_{zz}}{F^2}-\frac{F_z^2}{F^3}\right).
	\end{align*}
	Here $F_z=\omega_z/\sqrt k$ and $F_{zz}=(1-\omega_z^2)/(\sqrt k\,r)$.
	Dividing by $\mu$ and letting $\mu\longrightarrow0$, we have
	\begin{align}\label{eqn:5-1}
		\dot P_0(f_c)=r^{-3}G(\omega),\qquad
		G(\omega)=\sqrt{k}\big[1-(1+c_*^{-2})\omega_z^2\big].
	\end{align}
	
	For any $\gamma\in\R$ and $b\in C^\infty(\Sph^k)$, we have
	\begin{align*}
		\partial_r\big(r^\gamma b(\omega)\big)&=\gamma r^{\gamma-1}b(\omega),\\
		\partial_{rr}\big(r^\gamma b(\omega)\big)&=\gamma(\gamma-1)r^{\gamma-2}b(\omega).
	\end{align*}
	Since $\Delta_{\Sph^k}$ acts only on $b$, by \eqref{eqn:4-3},
	we obtain
	\begin{align*}
		L_c(r^\gamma b)=r^{\gamma-2}
		\left[\Delta_{\Sph^k}b+
		\left(\frac{k}{k+1}\gamma(\gamma-1)+k\gamma+k\right)b\right].
	\end{align*}
	In view of \eqref{eqn:5-1}, we require $\gamma-2=-3$, that is,
	$\gamma=-1$. Since $k\gamma+k=0$ in this case, we have
	\begin{align}\label{eqn:5-2}
		L_c\big(r^{-1}b(\omega)\big)
		=r^{-3}\left(\Delta_{\Sph^k}+\frac{2k}{k+1}\right)b(\omega).
	\end{align}
	
	By \eqref{eqn:5-1} and \eqref{eqn:5-2}, it suffices to find a
	solution of the equation
	\begin{align*}
		\Delta_{\Sph^k}b+\frac{2k}{k+1}b=-G
		\qquad\textnormal{on }\Sph^k.
	\end{align*}
	Since $G$ is a linear combination of $1$ and $\omega_z^2$, we
	claim that the above equation has a solution of the form
	$b=b_0+b_2\omega_z^2$ for some constants $b_0$ and $b_2$.
	
	Since $z^2=r^2\omega_z^2$, the formula for the Euclidean Laplacian
	in polar coordinates yields
	\begin{align*}
		2=\Delta z^2
		&=\left(\partial_{rr}+\frac{k}{r}\partial_r+
		\frac1{r^2}\Delta_{\Sph^k}\right)(r^2\omega_z^2)\\
		&=2(k+1)\omega_z^2+\Delta_{\Sph^k}(\omega_z^2).
	\end{align*}
	
	Writing $d_k=2k/(k+1)$, we have
	\begin{align*}
		(\Delta_{\Sph^k}+d_k)b
		&=b_2(2-2(k+1)\omega_z^2)+d_k(b_0+b_2\omega_z^2)\\
		&=(d_k b_0+2b_2)+(d_k-2(k+1))b_2\omega_z^2.
	\end{align*}
	Comparing the coefficients of $1$ and $\omega_z^2$ with those of
	$-G$, we obtain
	\begin{align*}
		d_k b_0+2b_2=-\sqrt k,\qquad
		(d_k-2(k+1))b_2=\sqrt k(1+c_*^{-2}).
	\end{align*}
	Since $0<d_k<2(k+1)$, this system has a unique solution
	\begin{align*}
		b_2=\frac{\sqrt k(1+c_*^{-2})}{d_k-2(k+1)},\qquad
		b_0=\frac{-\sqrt k-2b_2}{d_k}.
	\end{align*}
	
	For $Y\ne0$, the function $Q_c$ is defined by
	$Q_c(Y)=r^{-1}b(\omega)$. By the choice of $b_0$ and $b_2$, we have
	\begin{align}\label{eqn:5-3}
		\dot P_0(f_c)+L_c Q_c=0\qquad\textnormal{for all }r>0.
	\end{align}
	
	Notice that $Q_c(Y)=b_0/r+b_2z^2/r^3$ is singular at $Y=0$.
	Since we only need \eqref{eqn:5-3} for large $r$, we choose a
	smooth radial function $\chi$ such that $\chi(r)=0$ for $r\leq 1$
	and $\chi(r)=1$ for $r\geq 2$. Let's define
	\[
	Q(Y):=
	\begin{cases}
		\chi(r)Q_c(Y), & \textnormal{if }Y\ne0,\\
		0, & \textnormal{if }Y=0.
	\end{cases}
	\]
	By definition, $Q$ is smooth and even in $z$. For any $\lambda>0$
	and $Y\ne0$, we have $Q_c(\lambda Y)=\lambda^{-1}Q_c(Y)$.
	Differentiating this equality $j$ times with respect to $Y$, we obtain
	\[
	\lambda^j(D^j Q_c)(\lambda Y)=\lambda^{-1}D^j Q_c(Y).
	\]
	Taking $|Y|=1$ and $\lambda=r\geq 2$, we have
	$|D^j Q(rY)|\leq C_jr^{-1-j}$ since $D^jQ_c$ is bounded on
	$\Sph^k$. On $\overline B_2$, the smoothness of $Q$ implies
	that $D^jQ$ is bounded. In particular, all terms involving
	derivatives of $\chi$ are bounded and vanish outside $1\leq r\leq 2$.
	Combining these estimates, for any integer $j\geq 0$, we obtain
	\begin{align*}
		|D^j Q(Y)|\leq C_j\rho(Y)^{-1-j}
		\qquad\textnormal{for all }Y\in\R^{k+1}.
	\end{align*}
	
	\subsection{Differentiability of the nonlinear operator}
	
	In this subsection, we study the equation for $U$. Notice that
	$Q\notin\mathcal X$. In fact, if $b(\omega)\ne0$, then
	\begin{align*}
		r^\tau|Q(r\omega)|=r^{\tau-1}|b(\omega)|
		\longrightarrow\infty\qquad\textnormal{as }r\longrightarrow\infty,
	\end{align*}
	since $\tau>1$ and $Q=Q_c$ for $r\geq 2$.
	For $(\mu,U)$ in a neighborhood of $(0,0)$ in $\R\times\mathcal X$,
	let's define
	\begin{align}\label{eqn:5-4}
		\Phi(\mu,U):=P_\mu(f+\mu Q+U).
	\end{align}
	Although the immersion only requires $\mu\geq 0$, we consider
	both signs of $\mu$ in \eqref{eqn:2-2} so that we can apply the
	implicit function theorem at $\mu=0$.
	
	For any $s\in\R$ and $V\in\mathcal X$, differentiating
	\eqref{eqn:5-4} pointwise at $(0,0)$, we obtain
	\[
	\left.\frac{d}{dt}\Phi(ts,tV)(Y)\right|_{t=0}
	=s\big(\dot P_0(f)+LQ\big)(Y)+(LV)(Y).
	\]
	Here we understand $LQ$ in the sense of the differential expression
	\eqref{eqn:4-1}. By \textbf{Proposition~\ref{prop:4-1}}, we have
	$LV\in\mathcal Y$. To prove that $\dot P_0(f)+LQ$ also belongs to $\mathcal Y$,
	we must estimate the sum, since either term alone may be of order $r^{-3}$.
	We will show that, by \eqref{eqn:5-3}, their sum is of order
	$r^{-5}$. We also need the corresponding estimates for the
	nonlinear terms in the weighted H\"older norm.
	
	\begin{lemma}\label{lem:5-1}
		There exists some $\delta>0$ such that $\Phi$ is continuously
		Fr\'echet differentiable from the ball $|\mu|+\|U\|_{\mathcal X}<\delta$
		into $\mathcal Y$. Moreover, $D_U\Phi(0,0)=L$, and for all $(\mu,U)$
		in this ball, we have
		\begin{align}\label{eqn:5-5}
			\|D_U\Phi(\mu,U)-L\|_{\mathcal X\to\mathcal Y}
			\leq C\big(|\mu|+\|U\|_{\mathcal X}\big).
		\end{align}
	\end{lemma}
	
	\begin{proof}
		For $Z=(\mu,U)\in\R\times\mathcal X$, the norm of $Z$ is defined by
		$\|Z\|=|\mu|+\|U\|_{\mathcal X}$. We write $F=f+\mu Q+U$.
		By \eqref{eqn:4-7} and the estimates for $Q$, we have
		\begin{align*}
			|F-f|\leq C\|Z\|\rho^{-1},\qquad
			|DF-Df|\leq C\|Z\|\rho^{-2}.
		\end{align*}
		Since $f\geq c\rho$ for some constant $c>0$ and $\rho\geq 1$,
		if $C\|Z\|\leq c/2$, then
		$F\geq c\rho-(c/2)\rho^{-1}\geq(c/2)\rho$.
		Together with the upper bounds for $f$ and $|Df|$, these estimates
		imply that $F\asymp\rho$ and $|DF|\leq C$. By taking $\delta>0$
		sufficiently small, we may assume that
		$|\mu|/F^2\leq 4|\mu|/c^2\leq 1/2$ for all $\|Z\|<\delta$.
		For any $\xi\in\R^{k+1}$, we have
		\[
		\xi\cdot B\xi=|\xi|^2+\mu F^{-2}(\xi\cdot E)^2,
		\]
		which implies that $\tfrac12 I\leq B\leq 2I$ for either sign of
		$\mu$. In particular, $W^2=1+DF\cdot BDF\geq 1$.
		
		For $D=\overline B_4$ or $D=\mathcal A$, let's consider the map
		$\mathcal P(\lambda,V)=P_\lambda(V)$ from the open subset of
		$\R\times C^{2,\alpha}(D)$ where $V>0$ and $W^2>0$ into
		$C^{0,\alpha}(D)$.
		
		\noindent\textbf{Claim I.} If $|\lambda|$ and $\|V\|_{C^{2,\alpha}(D)}$
		are bounded and $V,W^2$ have uniform positive lower bounds, then
		the first two Fr\'echet derivatives of $\mathcal P$ are uniformly
		bounded.
		
		By \eqref{eqn:2-2}, $\mathcal P$ involves only products, sums
		and reciprocals of functions in $C^{0,\alpha}(D)$. The product
		estimate in the proof of \textbf{Proposition~\ref{prop:4-1}} implies
		$\|uv\|_{C^{0,\alpha}}\leq\|u\|_{C^{0,\alpha}}\|v\|_{C^{0,\alpha}}$.
		For $u\geq c>0$ and $x\ne y$, we have
		\[
		\frac{|u^{-1}(x)-u^{-1}(y)|}{|x-y|^\alpha}
		=\frac{|u(x)-u(y)|}{u(x)u(y)|x-y|^\alpha}
		\leq c^{-2}[u]_\alpha.
		\]
		
		If $\|w\|_\infty<c/2$, then
		$u+w\geq c/2$ and
		\[
		(u+w)^{-1}=u^{-1}-u^{-2}w+\frac{w^2}{u^2(u+w)}.
		\]
		By the estimate for $[u^{-1}]_\alpha$ applied to $u$ and $u+w$,
		both $u^{-1}$ and $(u+w)^{-1}$ are bounded in $C^{0,\alpha}(D)$
		whenever $u,w$ are bounded in this space. Hence the last term
		has norm at most $C\|w\|_{C^{0,\alpha}}^2$. This proves that the
		derivative of the map $u\mapsto u^{-1}$ in the direction $w$ is
		$-u^{-2}w$. Differentiating $-u^{-2}w_1$ in the direction $w_2$,
		we obtain $2u^{-3}w_1w_2$.
		
		For example, we consider $B=I+\lambda V^{-2}E\otimes E$ and
		$W^2=1+DV\cdot BDV$. In the direction $(s,v)$, we have
		\begin{align*}
			\delta B=(sV^{-2}-2\lambda V^{-3}v)E\otimes E,\qquad
			\delta W^2=2Dv\cdot BDV+DV\cdot(\delta B)DV.
		\end{align*}
		By the above estimates, the $C^{0,\alpha}$ norm of each expression
		is bounded by $C(|s|+\|v\|_{C^{2,\alpha}})$. If we differentiate
		once more, then each term contains one factor linear in each of
		the two directions. All other factors are bounded coefficients,
		derivatives of $V$ of order at most two, or powers of $V^{-1}$
		and $(W^2)^{-1}$. The same argument applies to all the terms of
		\eqref{eqn:2-2}, since the derivative of $D^2V$ in the direction
		$v$ is $D^2v$. This proves \textbf{Claim I}.
		
		On $\overline B_4$, the derivative of $(\mu,U)\mapsto(\mu,F)$
		in the direction $(s,v)$ is $(s,sQ+v)$, whose norm is bounded by
		$C(|s|+\|v\|_{\mathcal X})$. By \textbf{Claim I} and the chain rule,
		the first two derivatives of $\Phi$ with values in
		$C^{0,\alpha}(\overline B_4)$ are uniformly bounded.
		
		It remains to estimate $\Phi$ on the annuli $R\mathcal A$.
		Since $\mathcal A\subseteq\overline B_4$, we need only consider
		$R=2^\ell\geq 2$. For any such $R$, let's define
		\begin{align*}
			U_R(x):=R^{-1}U(Rx),\qquad T_R(Z)(x):=R\Phi(Z)(Rx)
			\qquad\textnormal{for all }x\in\mathcal A.
		\end{align*}
		Since $|Rx|\geq 2$, we have $\chi(|Rx|)=1$, which implies that
		$Q(Rx)=R^{-1}Q_c(x)$. It follows that
		\begin{align*}
			\frac{F(Rx)}{R}
			=f_R(x)+\frac{\mu}{R}Q(Rx)+U_R(x)
			=f_R(x)+\mu R^{-2}Q_c(x)+U_R(x).
		\end{align*}
		By the definition of the norm in \eqref{eqn:4-6}, we have
		$\|U(R\,\cdot)\|_{C^{2,\alpha}(\mathcal A)}
		\leq R^{-\tau}\|U\|_{\mathcal X}$.
		Dividing this inequality by $R$ and applying \eqref{eqn:4-9} to
		$F$, we obtain
		\begin{equation}\label{eqn:5-6}
			\begin{aligned}
				T_R(Z)&=\mathcal P(\mu R^{-2},f_R+\mu R^{-2}Q_c+U_R),\\
				\|U_R\|_{C^{2,\alpha}(\mathcal A)}
				&\leq R^{-\tau-1}\|U\|_{\mathcal X}.
			\end{aligned}
		\end{equation}
		Since $F\asymp\rho$, we have $F(Rx)/R\geq c/2$ for all
		$x\in\mathcal A$. By \eqref{eqn:4-11} and \eqref{eqn:5-6}, the
		$C^{2,\alpha}(\mathcal A)$ norm of $F(R\,\cdot)/R$ is bounded
		independently of $R$. Hence the constants in \textbf{Claim I}
		can be chosen independently of $R$.
		
		In the following, we denote the $C^{0,\alpha}(\mathcal A)$ norm by
		$\|\cdot\|_0$. Since $\mathcal Y=C^{0,\alpha}_{-\tau-2}$ by
		\eqref{eqn:4-8}, the weighted norm in \eqref{eqn:4-6} requires
		an estimate for
		\begin{align*}
			R^{\tau+2}\|\Phi(Z)(R\,\cdot)\|_0
			=R^{\tau+2}R^{-1}\|T_R(Z)\|_0
			=R^{\tau+1}\|T_R(Z)\|_0.
		\end{align*}
		Notice that $\tau+1=7/2$. If the term of order $R^{-2}$ in
		\eqref{eqn:5-6} did not cancel, the corresponding weighted term
		would be of order $R^{3/2}$.
		
		\noindent\textbf{Claim II.} There exists a constant $C>0$, independent
		of $R$, such that $\|\partial_\mu T_R(0)\|_0\leq CR^{-4}$.
		
		In fact, $T_R(0)=R P_0(f)(R\,\cdot)=0$. By \eqref{eqn:5-6},
		differentiating with respect to $\mu$ at $Z=0$ amounts to
		differentiating $\mathcal P$ at $(0,f_R)$ in the direction
		$R^{-2}(1,Q_c)$. Hence
		\[
		\begin{aligned}
			\partial_\mu T_R(0)
			&=R^{-2}\big(\dot P_0(f_R)+L_R Q_c\big)\\
			&=R^{-2}\big(D\mathcal P(0,f_R)-D\mathcal P(0,f_c)\big)[1,Q_c].
		\end{aligned}
		\]
		Here we used the fact that
		$D\mathcal P(0,f_c)[1,Q_c]=\dot P_0(f_c)+L_cQ_c=0$
		by \eqref{eqn:5-3}. As in \textbf{Section~\ref{sec:4}}, we write $e_R=f_R-f_c$.
		For $0\leq t\leq 1$, let's consider the function $V_t=f_c+t e_R$.
		By \eqref{eqn:4-11}, the functions $V_t$ have a common positive
		lower bound and a uniform $C^{2,\alpha}$ bound. Integrating the
		derivative of $D\mathcal P(0,V_t)[1,Q_c]$ with respect to $t$,
		we obtain
		\begin{align*}
			\partial_\mu T_R(0)
			=R^{-2}\int_0^1
			D^2\mathcal P(0,V_t)\big[(0,e_R),(1,Q_c)\big]\,dt.
		\end{align*}
		Since $(1,Q_c)$ is independent of $R$ on $\mathcal A$, by
		\textbf{Claim I} and \eqref{eqn:4-11}, we have
		\begin{align}\label{eqn:5-7}
			\|\partial_\mu T_R(0)\|_0
			\leq CR^{-2}\|f_R-f_c\|_{C^{2,\alpha}(\mathcal A)}
			\leq CR^{-4}.
		\end{align}
		This proves \textbf{Claim II}.
		
		For any $V\in\mathcal X$, we write $V_R(x)=R^{-1}V(Rx)$.
		By the linear estimate on $\mathcal A$, we have
		\begin{align*}
			D_U T_R(0)[V]=D\mathcal P(0,f_R)[0,V_R]=L_R V_R,\qquad
			\|L_R V_R\|_0\leq C R^{-\tau-1}\|V\|_{\mathcal X}.
		\end{align*}
		Hence the derivative in $U$ already satisfies the required estimate.
		
		We claim that the second derivative of $T_R$ is also of order
		$R^{-4}$ in operator norm. For $i=1,2$, if $H_i=(s_i,V_i)$, then
		the corresponding increment of the two arguments of $\mathcal P$
		in \eqref{eqn:5-6} is
		\[
		K_i=(R^{-2}s_i,\,R^{-2}s_i Q_c+(V_i)_R).
		\]
		By \eqref{eqn:5-6}, the norm of $K_i$ is bounded by
		\begin{align*}
			R^{-2}|s_i|\big(1+\|Q_c\|_{C^{2,\alpha}(\mathcal A)}\big)
			+R^{-\tau-1}\|V_i\|_{\mathcal X}.
		\end{align*}
		Since $\tau+1=7/2>2$, the above quantity is bounded by
		$CR^{-2}\|H_i\|$. Moreover, both arguments of $\mathcal P$ are
		affine functions of $Z$, so their second derivatives vanish.
		By the chain rule, $D^2T_R(Z)[H_1,H_2]=D^2\mathcal P[K_1,K_2]$,
		where we evaluate $D^2\mathcal P$ at the point in \eqref{eqn:5-6}.
		Applying \textbf{Claim I}, we obtain
		\begin{align}
			\|D^2T_R(Z)[H_1,H_2]\|_0
			&\leq C\prod_{i=1}^2
			\big(R^{-2}|s_i|+R^{-\tau-1}\|V_i\|_{\mathcal X}\big)\notag\\
			&\leq CR^{-4}\|H_1\|\|H_2\|.\label{eqn:5-8}
		\end{align}
		For $H=(s,V)$, we compute the derivative of $\Phi$ on each
		compact subset of $\R^{k+1}$. By the chain rule, we have
		\begin{align*}
			A_Z[H]=s\,\left.\partial_\lambda P_\lambda(F)\right|_{\lambda=\mu}
			+D_F P_\mu(F)[sQ+V],\qquad F=f+\mu Q+U.
		\end{align*}
		Here $F$ is fixed in the partial derivative with respect to
		$\lambda$. In particular, $R A_Z[H](R\,\cdot)=DT_R(Z)[H]$
		on $\mathcal A$, so the derivatives on overlapping annuli agree.
		By \eqref{eqn:5-7} and the estimate for $L_RV_R$, we have
		\begin{align*}
			R^{\tau+1}\|DT_R(0)[H]\|_0
			\leq C\big(R^{\tau-3}|s|+\|V\|_{\mathcal X}\big)\leq C\|H\|.
		\end{align*}
		Together with the estimate on $\overline B_4$, this implies that
		$A_0$ is a bounded linear map from $\R\times\mathcal X$ into
		$\mathcal Y$.
		
		If $\|Z\|<\delta$ and $\|Z+H\|<\delta$, then
		$\|Z+tH\|<\delta$ for all $0\leq t\leq 1$.
		For any $K\in\R\times\mathcal X$, integrating along this segment,
		we obtain
		\begin{align*}
			(DT_R(Z+H)-DT_R(Z))[K]
			&=\int_0^1 D^2T_R(Z+tH)[H,K]\,dt,\\
			T_R(Z+H)-T_R(Z)-DT_R(Z)[H]
			&=\int_0^1 (1-t)D^2T_R(Z+tH)[H,H]\,dt.
		\end{align*}
		By \eqref{eqn:5-8}, taking the supremum over all $\|K\|\leq 1$
		in the first equality and using $\int_0^1(1-t)\,dt=1/2$ in the
		second one, we have
		\begin{align*}
			R^{\tau+1}\|DT_R(Z+H)-DT_R(Z)\|_{\rm op}
			&\leq CR^{\tau-3}\|H\|,\\
			R^{\tau+1}\|T_R(Z+H)-T_R(Z)-DT_R(Z)[H]\|_0
			&\leq \tfrac12 CR^{\tau-3}\|H\|^2.
		\end{align*}
		Since $\tau-3=-1/2$, both bounds are uniform in $R$. Taking
		the supremum over all $R=2^\ell\geq 2$ and using the corresponding
		bounds on $\overline B_4$, we obtain
		\begin{align*}
			\|A_{Z+H}-A_Z\|_{\rm op}\leq C\|H\|,\qquad
			\|\Phi(Z+H)-\Phi(Z)-A_Z[H]\|_{\mathcal Y}\leq C\|H\|^2.
		\end{align*}
		At this point we have estimated the differences of functions
		defined locally. To see that $\Phi$ takes values in $\mathcal Y$,
		we apply both estimates with $Z=0$. Since $\Phi(0)=0$ and $A_0$
		is bounded, for every $\|H\|<\delta$ we have
		\begin{align*}
			\|A_H\|_{\rm op}&\leq\|A_0\|_{\rm op}+C\|H\|,\\
			\|\Phi(H)\|_{\mathcal Y}&\leq\|A_0\|_{\rm op}\|H\|+C\|H\|^2.
		\end{align*}
		The same estimates show precisely what the correction $\mu Q$
		cancels. Indeed, replacing $(1,Q_c)$ by $(1,0)$ in the integral
		preceding \eqref{eqn:5-7}, we obtain
		\[
		\|\dot P_0(f_R)-\dot P_0(f_c)\|_0
		\leq C\|f_R-f_c\|_{C^{2,\alpha}(\mathcal A)}\leq CR^{-2}.
		\]
		By \eqref{eqn:4-9}, $P_0(f_R)=0$. Taylor's formula in the
		parameter $\lambda=\mu R^{-2}$ and \textbf{Claim I} yield
		\begin{align*}
			\|R P_\mu(f)(R\,\cdot)-\mu R^{-2}\dot P_0(f_c)\|_0
			&\leq C\mu^2R^{-4}
			+|\mu|R^{-2}\|\dot P_0(f_R)-\dot P_0(f_c)\|_0\\
			&\leq C(|\mu|+\mu^2)R^{-4}.
		\end{align*}
		For $r\geq2$, choose $R=2^\ell$ with $R\leq r<2R$ and evaluate
		at $x=(r/R)\omega$. Since $\dot P_0(f_c)(x)=(R/r)^3G(\omega)$
		by \eqref{eqn:5-1}, we have
		\[
		P_\mu(f)(r\omega)=\mu r^{-3}G(\omega)+O\big((|\mu|+\mu^2)r^{-5}\big).
		\]
		The coefficient $G$ equals $\sqrt k$ when $\omega_z=0$.
		For the corrected profile, \eqref{eqn:5-7} and \eqref{eqn:5-8}
		instead yield
		\begin{align*}
			\|P_\mu(f+\mu Q)(R\,\cdot)\|_0
			&=R^{-1}\|T_R(\mu,0)\|_0\\
			&\leq R^{-1}\big(|\mu|\|\partial_\mu T_R(0)\|_0+C\mu^2R^{-4}\big)
			\leq C(|\mu|+\mu^2)R^{-5}.
		\end{align*}
		
		For arbitrary $Z$ in the ball, dividing the estimate for
		$\Phi(Z+H)-\Phi(Z)-A_Z[H]$ by $\|H\|$ and letting $H\longrightarrow0$,
		we conclude that $D\Phi(Z)=A_Z$. The estimate for $A_{Z+H}-A_Z$
		shows that $D\Phi$ is Lipschitz continuous. For $H=(0,V)$, we have
		$D_U\Phi(0,0)[V]=LV$. Hence
		\begin{align*}
			\|(D_U\Phi(Z)-L)[V]\|_{\mathcal Y}
			&\leq \|A_Z-A_0\|_{\rm op}\|V\|_{\mathcal X}\\
			&\leq C\|Z\|\|V\|_{\mathcal X}.
		\end{align*}
		Taking the supremum over all $\|V\|_{\mathcal X}\leq 1$, we obtain
		\eqref{eqn:5-5}.
	\end{proof}
	
	\subsection{Existence of solutions of the profile equation}
	
	We apply the implicit function theorem to \eqref{eqn:5-4} to
	obtain the following existence result.
	
	\begin{proposition}\label{prop:5-1}
		There exist a constant $\mu_0>0$ and a continuously differentiable
		map $U:(-\mu_0,\mu_0)\longrightarrow\mathcal X$ with $U(0)=0$ such that,
		for any $|\mu|<\mu_0$, we have
		\begin{align}\label{eqn:5-9}
			F_\mu=f+\mu Q+U(\mu),\qquad P_\mu(F_\mu)=0.
		\end{align}
		Moreover, $F_\mu$ is smooth, positive and even in $z$. For some
		constant $C>0$ independent of $\mu$, we have
		\[
		\|U(\mu)\|_{\mathcal X}\leq C|\mu|,\qquad
		C^{-1}\rho\leq F_\mu\leq C\rho,\qquad \sup|DF_\mu|\leq C
		\]
		and
		\begin{align}\label{eqn:5-10}
			|D^j(F_\mu-f)(Y)|\leq C|\mu|\rho^{-1-j}
			\qquad\textnormal{for all }Y\in\R^{k+1},\quad 0\leq j\leq 2.
		\end{align}
	\end{proposition}
	
	\begin{proof}
		Since $f$ is a solution of the equation $P_0(f)=0$, we have
		$\Phi(0,0)=0$. By \textbf{Lemma~\ref{lem:5-1}}, $\Phi$ is continuously
		differentiable in a neighborhood of $(0,0)$ and $D_U\Phi(0,0)=L$.
		We know from \textbf{Proposition~\ref{prop:4-1}} that $L$ has a bounded
		inverse from $\mathcal Y$ to $\mathcal X$. By the implicit function
		theorem~\cite[Theorem 15.1 and Corollary 15.1]{Dei}, there exist
		$\mu_0>0$ and a $C^1$ map $U:(-\mu_0,\mu_0)\longrightarrow\mathcal X$ such that
		$U(0)=0$ and $\Phi(\mu,U(\mu))=0$ for all $|\mu|<\mu_0$.
		This proves \eqref{eqn:5-9}. For each such $\mu$, the solution $U(\mu)$ is unique
		in a fixed ball about zero in $\mathcal X$.
		
		Since $U'$ is continuous at zero, by taking $\mu_0$ smaller if
		necessary, we have $\|U'(s)\|_{\mathcal X}\leq 1+\|U'(0)\|_{\mathcal X}$
		for all $|s|<\mu_0$. Hence, by $U(0)=0$, we obtain
		\begin{align*}
			\|U(\mu)\|_{\mathcal X}
			=\left\|\int_0^\mu U'(s)\,ds\right\|_{\mathcal X}\leq C|\mu|.
		\end{align*}
		By \eqref{eqn:4-7}, we have
		$|D^j U(\mu)(Y)|\leq C\|U(\mu)\|_{\mathcal X}\rho^{-\tau-j}$
		for $0\leq j\leq 2$. Combining this inequality with the estimate
		for $D^jQ$, we obtain
		\begin{align*}
			|D^j(F_\mu-f)|\leq|\mu||D^jQ|+|D^j U(\mu)|
			\leq C|\mu|\big(\rho^{-1-j}+\rho^{-\tau-j}\big),
		\end{align*}
		which implies \eqref{eqn:5-10} since $\rho\geq 1$ and $\tau>1$.
		By \textbf{Lemma~\ref{lem:3-1}} and \eqref{eqn:5-10}, for some $c_-,c_+>0$
		we have
		\begin{align*}
			c_-\rho-C|\mu|\rho^{-1}&\leq F_\mu\leq c_+\rho+C|\mu|\rho^{-1},\\
			|DF_\mu|&\leq1/\sqrt k+C|\mu|\rho^{-2}.
		\end{align*}
		Taking $C\mu_0\leq c_-/2$ proves the two uniform bounds on $F_\mu$
		and its gradient.
		
		We claim that $F_\mu(y,-z)=F_\mu(y,z)$ for all $(y,z)\in\R^{k+1}$.
		Let's consider the reflection $\sigma(y,z)=(y,-z)$. Since $f$ and
		$Q$ are even in $z$, it suffices to show that
		$U(\mu)\circ\sigma=U(\mu)$. Notice that
		$\|U(\mu)\circ\sigma\|_{\mathcal X}=\|U(\mu)\|_{\mathcal X}$.
		In fact, $\sigma$ maps each ball and annulus centered at zero
		onto itself and preserves distances in the H\"older quotients.
		Only the derivatives of odd order in $z$ change sign.
		
		Writing $\sigma$ also for the matrix of the reflection, we have
		\begin{align*}
			D(F\circ\sigma)(Y)=\sigma^t DF(\sigma Y),\qquad
			D^2(F\circ\sigma)(Y)=\sigma^t D^2F(\sigma Y)\sigma.
		\end{align*}
		For $\widetilde F=F\circ\sigma$, we denote the corresponding
		quantities at $Y$ by $\widetilde p,\widetilde B,\widetilde W$
		and evaluate $p,B,W$ for $F$ at $\sigma Y$. Since $\sigma^tE=-E$
		and $\sigma\sigma^t=I$, we obtain
		\begin{align*}
			\widetilde p=\sigma^t p,\qquad
			\widetilde B=\sigma^t B\sigma,\qquad
			\widetilde B\widetilde p=\sigma^t Bp,\qquad
			\widetilde W^2=1+\widetilde p\cdot\widetilde B\widetilde p=W^2.
		\end{align*}
		Hence both the principal matrix and the Hessian are conjugated
		by $\sigma$. Their contraction is unchanged, since for any two
		matrices $A$ and $H$ of the same size as $\sigma$, we have
		\begin{align*}
			(\sigma^t A\sigma):(\sigma^t H\sigma)
			=\tr(\sigma^t A^t H\sigma)=\tr(A^t H)=A:H.
		\end{align*}
		On the other hand, since $\widetilde F_z(Y)=-F_z(\sigma Y)$,
		we have $\widetilde F_z(Y)^2=F_z(\sigma Y)^2$. By \eqref{eqn:2-2},
		$P_\mu(F\circ\sigma)=P_\mu(F)\circ\sigma$. In particular,
		\begin{align*}
			\Phi(\mu,U(\mu)\circ\sigma)
			=P_\mu(F_\mu\circ\sigma)
			=P_\mu(F_\mu)\circ\sigma=0.
		\end{align*}
		By the uniqueness of $U(\mu)$ in the above ball, we must have
		$U(\mu)\circ\sigma=U(\mu)$. This proves our claim.
		
		It remains to prove that $F_\mu$ is smooth. For $p=DF_\mu$, the
		principal matrix in \eqref{eqn:2-2} is
		$\mathcal M=B-Bp\otimes Bp/W^2$. Since $B$ is symmetric and
		positive definite, $\langle v,w\rangle_B=v\cdot Bw$ is an inner
		product. By the Cauchy--Schwarz inequality, we have
		$(\xi\cdot Bp)^2\leq(\xi\cdot B\xi)(p\cdot Bp)$, which implies that
		\begin{align*}
			\xi\cdot\mathcal M\xi
			&=\xi\cdot B\xi-\frac{(\xi\cdot Bp)^2}{1+p\cdot Bp}\\
			&\geq(\xi\cdot B\xi)
			\left(1-\frac{p\cdot Bp}{1+p\cdot Bp}\right)
			=\frac{\xi\cdot B\xi}{1+p\cdot Bp}.
		\end{align*}
		Since $(\xi\cdot Bp)^2\geq 0$, we also have
		$\xi\cdot\mathcal M\xi\leq\xi\cdot B\xi$. By
		$\tfrac12 I\leq B\leq 2I$ and $p\cdot Bp\leq 2\|DF_\mu\|_\infty^2$,
		we obtain
		\begin{align*}
			2|\xi|^2\geq \xi\cdot B\xi\geq \xi\cdot\mathcal M\xi
			\geq \frac{\xi\cdot B\xi}{1+p\cdot Bp}
			\geq \frac{|\xi|^2}{2(1+2\|DF_\mu\|_\infty^2)}.
		\end{align*}
		Hence the equation is uniformly elliptic. With $\mathcal M(Y)$
		evaluated at $F_\mu$, let's define
		\begin{align*}
			g_\mu(Y):=F_\mu^{-1}+\frac{\mu(F_\mu)_z^2}{F_\mu^3 W^2}.
		\end{align*}
		It follows that $u=F_\mu$ satisfies the linear equation
		$\mathcal M(Y):D^2u=g_\mu(Y)$. Since $F_\mu>0$ and $W^2>0$,
		both $\mathcal M$ and $g_\mu$ depend smoothly on $F_\mu$ and
		$DF_\mu$. In particular, $F_\mu\in C^{2,\alpha}_{\rm loc}$ implies
		that $\mathcal M,g_\mu\in C^{1,\alpha}_{\rm loc}$.
		By the interior regularity theorem~\cite[Theorem 6.17]{GT}, we have
		$F_\mu\in C^{3,\alpha}_{\rm loc}$. More generally, if
		$F_\mu\in C^{m,\alpha}_{\rm loc}$ for some integer $m\geq 2$, then
		$\mathcal M,g_\mu\in C^{m-1,\alpha}_{\rm loc}$. Applying the same
		theorem, we obtain $F_\mu\in C^{m+1,\alpha}_{\rm loc}$. By induction,
		$F_\mu$ is smooth. This completes the proof.
	\end{proof}
	
	\section{Proof of \textbf{Theorem~\ref{thm:1-1}}}\label{sec:6}
	
	In this section, we prove \textbf{Theorem~\ref{thm:1-1}}. Throughout this
	section, we denote by $F_\mu$ the solution obtained in
	\textbf{Proposition~\ref{prop:5-1}}. In view of \textbf{Lemma~\ref{lem:2-2}} and
	\textbf{Proposition~\ref{prop:2-1}}, we need to prove two inequalities.
	For stability, we need a positive supersolution of the linearized
	equation at $F_\mu$. To determine the number of preimages of each
	point, we need to show that $\partial_zF_\mu(y,z)>0$ for all $z>0$.
	
	\begin{lemma}\label{lem:6-1}
		For all sufficiently small $\mu\geq 0$, the function $\psi=f^{-\tau}$
		satisfies
		\begin{align}\label{eqn:6-1}
			D_FP_\mu(F_\mu)[\psi]\leq -\frac1{48}f^{-\tau-2}
			\qquad\textnormal{for all }Y\in\R^{k+1}.
		\end{align}
	\end{lemma}
	
	\begin{proof}
		We write $L_\mu=D_FP_\mu(F_\mu)$. Since $F_\mu=f+\mu Q+U(\mu)$,
		for each $V\in\mathcal X$ we have
		\[
		D_U\Phi(\mu,U(\mu))[V]
		=\left.\frac{d}{dt}P_\mu(F_\mu+tV)\right|_{t=0}=L_\mu V.
		\]
		We can take $V=\psi$ since $\psi\in\mathcal X$, as shown after
		\eqref{eqn:4-11}. By \eqref{eqn:5-5} and \textbf{Proposition~\ref{prop:5-1}},
		\begin{align*}
			\|(L_\mu-L)\psi\|_{\mathcal Y}
			&\leq\|D_U\Phi(\mu,U(\mu))-L\|_{\mathcal X\to\mathcal Y}
			\|\psi\|_{\mathcal X}\\
			&\leq C\big(\mu+\|U(\mu)\|_{\mathcal X}\big)\|\psi\|_{\mathcal X}
			\leq C'\mu.
		\end{align*}
		
		For $\mathcal E_\mu=(L_\mu-L)\psi$, by \eqref{eqn:4-7} and
		$f\asymp\rho$ we obtain
		\begin{align*}
			|\mathcal E_\mu(Y)|
			&\leq C\|(L_\mu-L)\psi\|_{\mathcal Y}\rho^{-\tau-2}\\
			&\leq C'\mu\rho^{-\tau-2}\leq C_1\mu f^{-\tau-2}.
		\end{align*}
		
		Combining this inequality with \eqref{eqn:4-5}, we obtain
		\begin{align*}
			L_\mu\psi=L\psi+\mathcal E_\mu
			\leq \left(-\frac1{24}+C_1\mu\right)f^{-\tau-2}
			\leq-\frac1{48}f^{-\tau-2}
		\end{align*}
		provided that $C_1\mu\leq 1/48$. Since the two estimates contain
		the same power of $f$, this choice of $\mu$ is independent of $Y$.
	\end{proof}
	
	For any fixed $y$, we have $\partial_z f(y,z)\longrightarrow 0$ as
	$z\downarrow 0$. Hence the estimate
	$|\partial_z(F_\mu-f)|\leq C\mu\rho^{-2}$ alone does not imply the
	positivity of $\partial_zF_\mu$ near $z=0$. In the following lemma,
	we use the evenness of $F_\mu$ in $z$ to obtain an estimate which
	also tends to zero with $z$.
	
	\begin{lemma}\label{lem:6-2}
		For all sufficiently small $\mu\geq 0$, we have
		\begin{align*}
			\partial_z F_\mu(y,z)>0
			\qquad\textnormal{for all }y\in\R^k\quad\textnormal{and}\quad z>0.
		\end{align*}
	\end{lemma}
	
	\begin{proof}
		Let's define $w(r):=\sqrt{1+f'(r)^2}$. Since
		$(f'/w)'=f''/w^3$, by \eqref{eqn:3-2} we have
		\[
		\left(\frac{r^kf'}w\right)'
		=\frac{r^k}w\left(\frac{f''}{1+f'^2}+\frac{k f'}r\right)
		=\frac{r^k}{fw}.
		\]
		Both $f$ and $w$ are increasing by \eqref{eqn:3-3}. Integrating
		from $0$ to $r>0$ and using $f'(0)=0$, we obtain
		\[
		\frac{r^kf'(r)}{w(r)}
		=\int_0^r\frac{t^k}{f(t)w(t)}\,dt
		\geq\frac{r^{k+1}}{(k+1)f(r)w(r)}.
		\]
		Since $f\leq C\rho$, for $z>0$ we have
		\[
		\partial_z f(y,z)=\frac{zf'(r)}r
		\geq\frac{z}{(k+1)f(r)}\geq\frac{cz}{\rho},
		\qquad c=\frac1{(k+1)C}.
		\]
		
		For fixed $y$, let's define $b:=1+|y|^2$ and $D_\mu:=F_\mu-f$.
		Since $D_\mu$ is even in $z$, we have $\partial_z D_\mu(y,0)=0$.
		By \eqref{eqn:5-10} with $j=2$, for every $z>0$ we obtain
		\begin{align*}
			|\partial_z D_\mu(y,z)|
			&=\left|\int_0^z\partial_{zz}D_\mu(y,t)\,dt\right|
			\leq C_0\mu\int_0^z\frac{dt}{(b+t^2)^{3/2}}\\
			&=C_0\mu\left[\frac{t}{b\sqrt{b+t^2}}\right]_{t=0}^{t=z}
			=\frac{C_0\mu z}{b\rho}\leq\frac{C_0\mu z}{\rho}.
		\end{align*}
		The constant $C_0$ is independent of $y,z$ and $\mu$. If
		$C_0\mu\leq c/2$, then
		\[
		\partial_zF_\mu(y,z)\geq(c-C_0\mu)\frac z\rho
		\geq\frac{cz}{2\rho}>0.
		\]
	\end{proof}
	
	We can now prove \textbf{Theorem~\ref{thm:1-1}} by applying the two
	lemmas to the same function $F_\mu$.
	
	\begin{proof}
		For $n\geq7$ we have $k=n-2\geq5$. We choose $0<\mu<\mu_0$
		so small that both \textbf{Lemma~\ref{lem:6-1}} and
		\textbf{Lemma~\ref{lem:6-2}} apply to $F_\mu$.
		
		For $a=\sqrt{\mu}$, the map $X_a$ is defined by
		\begin{align*}
			X_a(Y,\theta)=\big(Y+a\theta E,F_\mu(Y)e(\theta)\big),
			\qquad (Y,\theta)\in\R^{k+1}\times\R=\R^n.
		\end{align*}
		Since $F_\mu>0$, by \textbf{Lemma~\ref{lem:2-1}}, $X_a$ is a smooth
		immersion with a globally defined unit normal as in \eqref{eqn:2-4}.
		Moreover, $WH=P_\mu(F_\mu)=0$ and $W\geq 1$, which implies that
		$X_a$ is minimal.
		
		Since $\psi=f^{-\tau}>0$, by \eqref{eqn:6-1} we have
		\[
		\frac{D_FP_\mu(F_\mu)[\psi]}{\psi}
		\leq-\frac{f^{-\tau-2}}{48f^{-\tau}}=-\frac1{48f^2}.
		\]
		By \eqref{eqn:2-6}, for every $\phi\in C_c^\infty(\R^{k+1}\times\R)$,
		\[
		\int\big(|\nabla_g\phi|^2-|A|^2\phi^2\big)\,d\vol_g
		\geq\frac1{48}\int\frac{\phi^2}{f^2}\,d\vol_g\geq0.
		\]
		This proves stability for all compactly supported normal variations,
		including those for which $\phi$ depends on $\theta$.
		
		By \textbf{Proposition~\ref{prop:5-1}}, $F_\mu\asymp\rho$,
		$\sup |DF_\mu|<\infty$ and $F_\mu$ is even in $z$.
		By \textbf{Lemma~\ref{lem:6-2}}, $\partial_zF_\mu(y,z)>0$ for $z>0$.
		Hence $F_\mu$ satisfies \eqref{eqn:2-7}.
		
		By \textbf{Proposition~\ref{prop:2-1}}(a) and (b), the immersion
		is complete and proper. Since $k+3=n+1$, the bounds in
		\eqref{eqn:2-8} are precisely \eqref{eqn:1-1}. Part (c) of the same
		proposition proves the assertions about the number of preimages
		and the transverse intersection of the two sheets.
	\end{proof}
	
	\appendix
	\section{Volume growth of the immersion when \texorpdfstring{$a=0$}{a=0}}\label{sec:A}
	
	In this appendix, we study the immersion $X_0$ obtained by taking
	$a=0$ and $F=f$ in \eqref{eqn:2-1}. Since $\theta$ varies in $\R$,
	we can write $X_0$ as the composition of the two maps
	\begin{align*}
		(Y,\theta)\longmapsto (Y,e(\theta))
		\longmapsto (Y,f(|Y|)e(\theta)).
	\end{align*}
	The map $(Y,\theta)\mapsto(Y,e(\theta))$ is a covering of
	$\R^{k+1}\times\Sph^1$. The second map is an embedding. Indeed,
	its first component determines $Y$, and division of its second
	component by $f(|Y|)>0$ determines $e(\theta)$. With the induced
	metrics, the covering is a local isometry.
	
	The dilation field $h$ allows us to check stability on the covering
	directly. We also determine the leading term of the volume of
	an intrinsic ball.
	
	\begin{proposition}\label{prop:A-1}
		The immersion $X_0$ is complete, two-sided, minimal and stable.
		For $o=(0,0)$, we have the following properties.
		\begin{enumerate}[(a)]
			\item $V_{\rm ext}(R)=\infty$ for all $R>0$.
			\item The intrinsic volume satisfies
			\begin{align}\label{eqn:A-1}
				\lim_{R\longrightarrow\infty}\frac{V_{\rm int}(R)}{R^{n+1}}
				= \frac{2|\Sph^k|}{\sqrt k\,c_*^{k+1}n(n+1)},
				\qquad\textnormal{where}\quad c_*=\sqrt{1+1/k}.
			\end{align}
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		Since $f\geq 1$, by taking $a=0$ in \eqref{eqn:2-3}, we have
		\[
		g=|dY|^2+df^2+f^2d\theta^2\geq |dY|^2+d\theta^2.
		\]
		If $p_j=(Y_j,\theta_j)$ is a Cauchy sequence for $d_g$, then
		$|p_i-p_j|\leq d_g(p_i,p_j)$, so $p_j$ converges to some
		$p=(Y,\theta)$ in the Euclidean metric. We join $p_j$ to
		$(Y,\theta_j)$ by a line segment and vary the angle at $Y$.
		Since $|Df|\leq1/\sqrt k$, we have
		\begin{align*}
			d_g(p_j,p)
			&\leq \sqrt{1+\|Df\|_\infty^2}\,|Y_j-Y|
			+f(|Y|)\,|\theta_j-\theta|\\
			&\leq c_*|Y_j-Y|+f(|Y|)\,|\theta_j-\theta|\longrightarrow0.
		\end{align*}
		This proves completeness. By \eqref{eqn:3-2}, $P_0(f)=0$ for
		$r>0$. At $Y=0$, we have $Df(0)=0$ and, by \eqref{eqn:3-6},
		\[
		P_0(f)(0)=\tr D^2f(0)-\frac1{f(0)}
		=\frac{k+1}{k+1}-1=0.
		\]
		Hence $X_0$ is minimal and two-sided by \textbf{Lemma~\ref{lem:2-1}}.
		Since $h=f-rf'>0$ by \eqref{eqn:3-4}, we obtain a positive solution
		of the Jacobi equation. In fact, by \eqref{eqn:4-2} and
		\eqref{eqn:2-5}, we have
		\[
		J(h/W)=W^{-1}Lh=0,\qquad W(r)=\sqrt{1+f'(r)^2}.
		\]
		Taking $\psi=h$ and $\eta=h/W$ in \eqref{eqn:2-6}, we see that the right hand
		side is the integral of a square. Hence $X_0$ is stable.
		
		\noindent (a) For any $R>0$, by the continuity of $X_0$ at $o$,
		there exists some $0<\varepsilon<\pi$ such that
		\begin{align*}
			X_0(U)\subseteq B_R^{\R^{n+1}}(X_0(o)),\qquad
			U:=\{(Y,\theta):|Y|<\varepsilon,\ |\theta|<\varepsilon\}.
		\end{align*}
		For each $j\in\mathbb Z$, the translation $T_j$ is defined by
		$T_j(Y,\theta):=(Y,\theta+2\pi j)$. Since $X_0\circ T_j=X_0$,
		each $T_j(U)$ lies in the inverse image of the same ball.
		Moreover, $T_j$ preserves the volume element $fW\,dY\,d\theta$,
		and the intervals $|\theta-2\pi j|<\varepsilon$ are pairwise
		disjoint. Hence for any positive integer $N$, we have
		\begin{align*}
			V_{\rm ext}(R)\geq\sum_{j=-N}^N\vol_g(T_j(U))
			=(2N+1)\vol_g(U).
		\end{align*}
		Since $\vol_g(U)>0$, letting $N$ go to infinity, we obtain
		$V_{\rm ext}(R)=\infty$.
		
		\noindent (b) In order to estimate the intrinsic volume, we write
		$Y=r\omega$ for $r>0$ and $\omega\in\Sph^k$. By differentiating
		$\omega\cdot\omega=1$, we have $\omega\cdot d\omega=0$. Hence
		\begin{align*}
			|dY|^2=|\omega\,dr+r\,d\omega|^2
			=dr^2+2r(\omega\cdot d\omega)\,dr+r^2|d\omega|^2
			=dr^2+r^2g_{\Sph^k},
		\end{align*}
		where $g_{\Sph^k}$ denotes the metric of the unit sphere.
		Since $df=f'(r)\,dr$, we obtain
		\begin{align*}
			g&=W^2dr^2+r^2g_{\Sph^k}+f^2d\theta^2,\\
			d\vol_g&=f(r)W(r)r^k\,dr\,d\omega\,d\theta.
		\end{align*}
		
		For any $r\geq 0$, let's define
		\[
		s(r):=\int_0^r W(t)\,dt.
		\]
		We claim that there exists a constant $C>0$ such that
		\begin{align*}
			|\theta|+s(r)-C\leq d_g(o,(Y,\theta))\leq|\theta|+s(r)
			\qquad\textnormal{for all }(Y,\theta)\in\R^{k+1}\times\R.
		\end{align*}
		In fact, since $f(0)=1$, the length of the curve from $(0,0)$ to
		$(0,\theta)$ along the angular direction is $|\theta|$. At the
		fixed angle $\theta$, the radial segment from $(0,\theta)$ to
		$(Y,\theta)$ has length $s(r)$. Joining the two curves, we obtain
		the upper bound.
		
		For the lower bound, let's define
		\[
		q_0(r):=\int_0^r W(t)\sqrt{1-f(t)^{-2}}\,dt.
		\]
		Consider a piecewise smooth curve $\gamma(t)=(Y(t),\theta(t))$
		from $o$ to $(Y,\theta)$, with $0\leq t\leq1$.
		Since $\big||Y(t)|-|Y(t')|\big|\leq|Y(t)-Y(t')|$, the function
		$r(t)=|Y(t)|$ is absolutely continuous and
		$|\dot r|\leq|\dot Y|$ almost everywhere. Using $df=f'(r)\,dr$
		along the curve, we obtain almost everywhere
		\begin{align*}
			|\dot\gamma|_g^2
			&=|\dot Y|^2+f'(r)^2\dot r^2+f(r)^2\dot\theta^2\\
			&\geq W(r)^2\dot r^2+f(r)^2\dot\theta^2.
		\end{align*}
		The vector $(\sqrt{1-f^{-2}},\pm f^{-1})$ has length one.
		By the chain rule and the Cauchy--Schwarz inequality,
		\begin{align*}
			\frac{d}{dt}\big(q_0(r(t))\pm\theta(t)\big)
			&=\sqrt{1-f^{-2}}\,W\dot r\ \pm f^{-1}(f\dot\theta)\\
			&\leq\big(W^2\dot r^2+f^2\dot\theta^2\big)^{1/2}
			\leq|\dot\gamma|_g.
		\end{align*}
		These inequalities also apply to curves through $Y=0$, since
		$f'(0)=q_0'(0)=0$. Integrating and taking the larger of the
		two bounds, we have $q_0(r)+|\theta|\leq\operatorname{length}_g(\gamma)$.
		Taking the infimum over $\gamma$, we obtain
		\[
		|\theta|+q_0(r)\leq d_g(o,(Y,\theta))\leq|\theta|+s(r).
		\]
		
		On the other hand, for any $0\leq u\leq 1$, we have
		\[
		1-\sqrt{1-u}=\frac{u}{1+\sqrt{1-u}}\leq u.
		\]
		Taking $u=f(t)^{-2}$ and using $W\leq c_*$ and
		$f(t)\asymp(1+t^2)^{1/2}$, we obtain
		\begin{align*}
			0\leq s(r)-q_0(r)
			&=\int_0^r W(t)\left(1-\sqrt{1-f(t)^{-2}}\right)\,dt\\
			&\leq\int_0^r\frac{W(t)}{f(t)^2}\,dt
			\leq C_0\int_0^\infty\frac{dt}{1+t^2}
			=\frac{\pi C_0}2=:C.
		\end{align*}
		This proves the claim. By \eqref{eqn:3-5}, for $r\geq1$ we have
		\begin{align*}
			|W(r)-c_*|
			&=\frac{|f'(r)-1/\sqrt k|\,(f'(r)+1/\sqrt k)}{W(r)+c_*}
			\leq\frac{C_1}{1+r^2}.
		\end{align*}
		By continuity we may increase $C_1$ so that the same bound holds
		on $[0,1]$. Integrating from $0$ to $r$, we obtain
		\[
		|s(r)-c_*r|\leq C_1\arctan r\leq\frac{\pi C_1}{2}.
		\]
		Consequently, with $C_2=C+\pi C_1/2$, we have
		\[
		\big|d_g(o,(Y,\theta))-(|\theta|+c_*r)\big|\leq C_2.
		\]
		For $T>0$, the region $E(T)$ is defined by
		$E(T)=\{(Y,\theta):|\theta|+c_*r<T\}$. If $R>C_2$, then
		\[
		E(R-C_2)\subseteq B_R^g(o)\subseteq E(R+C_2).
		\]
		
		By \eqref{eqn:3-5} and the estimate for $W-c_*$, for $r\geq1$ we have
		\[
		fW-\frac{c_*r}{\sqrt k}
		=W(f-f_c)+\frac r{\sqrt k}(W-c_*)=O(r^{-1}).
		\]
		In particular, the difference on the left is bounded on $[0,\infty)$.
		For $m\geq0$, direct integration yields
		\begin{align*}
			\int_0^{T/c_*}(T-c_*r)r^m\,dr
			&=\left[\frac{Tr^{m+1}}{m+1}-\frac{c_*r^{m+2}}{m+2}\right]_0^{T/c_*}
			=\frac{T^{m+2}}{c_*^{m+1}(m+1)(m+2)}.
		\end{align*}
		Since the length of the interval in $\theta$ is $2(T-c_*r)$ for
		$0\leq r<T/c_*$, applying this formula with $m=k+1$ and $m=k$ we obtain
		\begin{align*}
			\vol_g(E(T))
			&=2|\Sph^k|\int_0^{T/c_*}(T-c_*r)f(r)W(r)r^k\,dr\\
			&=\frac{2|\Sph^k|\,T^{k+3}}{\sqrt k\,c_*^{k+1}(k+2)(k+3)}
			+O(T^{k+2}).
		\end{align*}
		For $T=R\pm C_2$, we have $T^{k+3}=R^{k+3}+O(R^{k+2})$.
		The inclusions above and $n=k+2$ now imply \eqref{eqn:A-1}.
	\end{proof}

	\smallskip
	\noindent\textbf{Declaration of AI usage.}
	ChatGPT 6.3 Astra was used to help explore the proof.
	ChatGPT also helped combine the arguments and edit the exposition.
	The author takes full responsibility for the contents of the paper.
	
	\hypersetup{urlcolor=magenta!63!black}
	
\end{document}